\documentclass[12pt,a4paper]{article}
\usepackage[margin=30mm,headheight=16pt,footskip=13mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,enumitem,booktabs,array,tabularx,tikz,fancyhdr}
\usetikzlibrary{arrows.meta,positioning,calc,fit}
\definecolor{ink}{RGB}{22,53,88}
\definecolor{sea}{RGB}{0,96,94}
\definecolor{mist}{RGB}{239,246,246}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={The Computational Spectra of Isomorphic Test Algebras},pdfauthor={David Ganz},pdfsubject={Effective presentations, antichains and the degrees of satisfiability},pdfkeywords={Computability, Boolean algebras, Turing degrees, monadic second-order logic, graph classes}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\setlist{leftmargin=*,itemsep=2pt}
\allowdisplaybreaks[2]
\title{\bfseries\color{ink}The Computational Spectra of\\ Isomorphic Test Algebras\\[6pt]
\large Effective Presentations, Antichains and the\\ Degrees of Satisfiability}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct two subgraph-closed classes of finite graphs of maximum
degree two. Both have logarithmic-space membership and decidable
monadic second-order satisfiability. A bijection between their objects
carries the Boolean algebra of definable sets of one class onto that of
the other. Yet the spectra of satisfiability degrees on their subgraph-closed
subclasses differ.
On the first class every computably enumerable degree occurs already
on a logarithmic-space subgraph ideal. On the second the halting degree occurs,
but every nonzero degree below or equal to a prescribed low oracle
can be excluded, even among all computable subgraph ideals.

The proof characterizes the degrees of testing whether a computable
selection meets a given member of an effective Boolean algebra of sets.
When finiteness is decidable and finite tests can be exhausted effectively, a nonzero
computably enumerable degree occurs exactly when it computes an infinite
sequence of pairwise disjoint nonzero elements modulo finite sets.
We separate the contribution of finite tests when only finiteness is
decidable. We realize every nontrivial computable countable Boolean algebra as a
quotient of periodic tests on cycle lengths. We also prove a
well-quasi-order dichotomy for monadic second-order definable subgraph
ideals and for regular languages closed under contiguous factors.
On monadically definable subgraph ideals of maximum degree two,
the full spectrum occurs for monadic logic exactly when the largest
cycle length is unbounded, and for first-order logic exactly when
the second largest is unbounded.
\end{abstract}

\begin{center}
\begin{minipage}{.9\linewidth}\small
\end{minipage}
\end{center}
\clearpage
\begingroup\footnotesize\tableofcontents\endgroup
\clearpage

\section{Introduction}\label{sec:intro}

For a class of finite graphs one may ask three questions.
Can we recognize the graphs in the class? Can we decide whether
a given sentence holds in at least one of them? Which degrees of
undecidability can the second question have if we pass to subclasses
while keeping the first question easy?

These questions are already distinct for graphs made of paths and
cycles. A cycle admits a test for each possible length. Monadic
second-order logic can also ask whether the length is divisible by
a given integer. Thus one sentence can test infinitely many lengths
at once. Suppose we allow cycles only at certain lengths and insist
that every path and every disjoint union of paths remain available.
The allowed cycles can be chosen independently, since every proper
subgraph of one of them is already among the required graphs. We can
study the resulting logical problem by asking which sets of lengths
can be distinguished, and how a description of such a set is supplied.

Here is a first example. Put a cycle at length $s!+3!$ whenever
an enumerator has printed a specified symbol by step $s$, where $s>3$.
Recognizing a proposed cycle needs only a short simulation. Asking
whether there is \emph{any} cycle at one of these lengths can require
waiting indefinitely. To obtain a single class encoding infinitely
many questions, replace $3!$ by $r!$ and assign a different $r$ to
each question. The residue of $s!+r!$ modulo $(r+1)!$ equals $r!$.
Among the permitted sums with $2\le r<s$ this congruence identifies
the smaller index uniquely. The more delicate question is whether
other sentences recover information beyond the questions we placed
there. Section~\ref{sec:realize} proves the matching upper bound.

This example uses a convenient sequence of residue tests. Our main
result concerns what happens when the existence of such a sequence
is separated from the ability to compute one.

\subsection{A separation on graphs of degree two}

All graphs are finite, simple and undirected, considered up to
isomorphism. An \emph{ideal} here means a downward closed family,
with no directedness condition. A subgraph ideal is closed under
deletion of vertices and edges. A linear forest is a disjoint union
of paths, including paths on one vertex and the empty union. For
$U\subseteq\{3,4,\ldots\}$ write
\[
 \mathcal G(U)=\{\text{linear forests}\}\ \cup\ \{C_n:n\in U\},
\]
where $C_n$ is the single cycle on $n$ vertices. In particular, a
graph with a cycle component and an isolated vertex is absent.

For a logic $L$ and a class $X$ set
\[
 \begin{gathered}\mathcal B_L(X)=\{\{G\in X:G\models\varphi\}:\varphi\in L\},
 \\
 \mathrm{SAT}_L(X)=\{\varphi\in L:(\exists G\in X)\ G\models\varphi\}.\end{gathered}
\]
The first expression is a Boolean algebra of sets when $L$ has the
Boolean connectives. The second is a set of sentence codes.
We use the usual logic $\mathrm{MSO}_1$ with vertex and vertex-set
variables, and $\mathrm{MSO}_2$ with edge and edge-set variables as
well. Their finite syntax and finite model semantics will be specified
when we need the automata translations.

Let $\mathcal R$ be a membership bound, either computable or
deterministic logarithmic space on explicitly presented graphs.
Define the spectrum
\[
 \operatorname{Spec}_{L,\mathcal R}(X)
 =
 \{\deg_T\mathrm{SAT}_L(K):
 K\subseteq X,\ K\text{ a subgraph ideal in }\mathcal R\}.
\]
This spectrum always consists of computably enumerable (c.e.) degrees.
One can search through the finite graphs and evaluate a sentence on
each graph admitted by the membership test. We denote the computable
degree by $\mathbf 0$, the halting degree by $\mathbf 0'$, and the
collection of c.e. degrees by $\mathcal E$. A set $P$ is low if its
Turing jump is equivalent to the halting problem.

\begin{mainthm}[Isomorphic tests and different spectra]\label{main:graph}
For every low $P$ there are two sets of lengths $U_0,U_1$ with the
following properties. Write $X_i=\mathcal G(U_i)$.
\begin{enumerate}
\item Each $X_i$ has logarithmic-space membership and decidable
$\mathrm{MSO}_2$ satisfiability.
\item A bijection $f:X_0\longrightarrow X_1$ fixes the linear forests
and induces an isomorphism
$\mathcal B_L(X_0)\longrightarrow\mathcal B_L(X_1)$ by direct image,
for both $L=\mathrm{MSO}_1$ and $L=\mathrm{MSO}_2$.
On the cycles, each test algebra modulo finite sets is isomorphic
to the algebra of finite and cofinite subsets of $\mathbb N$.
\item For each of these logics, and for either membership bound,
\begin{align*}
 \operatorname{Spec}_{L,\mathcal R}(X_0)&=\mathcal E,\\
 \mathbf 0'&\in\operatorname{Spec}_{L,\mathcal R}(X_1),\\
 \operatorname{Spec}_{L,\mathcal R}(X_1)\cap
 \{\mathbf d:\mathbf d\leq\deg_T P\}&=\{\mathbf 0\}.
\end{align*}
\end{enumerate}
\end{mainthm}

Taking a noncomputable low c.e. set $P$ gives distinct spectra.
We give a construction of such a set below. The bijection matches
definable sets in both directions. It need not take the test of a
given sentence to the test of the \emph{same} sentence. Indeed a
sentence can specify an exact length. The theorem also makes no
assertion that $f$ preserves the subgraph order on the entire class.
The difference in the spectra already occurs on the selectable cycles,
where containment between distinct available objects never holds.
The role of the forests is to make the graph classes downward closed.

\subsection{The invariant on the selectable objects}

Consider any computable domain $U$ of indices with tests $T_i\subseteq U$.
A selection $S\subseteq U$ gives a hit set
\[
             H_S=\{i:T_i\cap S\ne\varnothing\}.
\]
Let $A$ be the quotient of the test algebra by finite symmetric
difference. A disjoint sequence in $A$ will always mean an infinite
sequence of nonzero elements, pairwise disjoint in the quotient.
Representatives may meet in finitely many objects. Subtracting the
earlier representatives from each later one removes these intersections.

\begin{mainthm}[Hit degrees]\label{main:hit}
Suppose that membership in the tests is uniformly computable, the
Boolean operations and singleton tests are effective on codes, and
one can decide finiteness and list the members of each finite test.
Then
\[
 \{\deg_T H_S:S\text{ computable}\}
 =
 \{\mathbf 0\}\cup
 \{\mathbf d\in\mathcal E:\mathbf d\text{ computes a disjoint sequence in }A\}.
\]
\end{mainthm}

Theorem~\ref{thm:criterion} gives a version with only decidable
finiteness. There the degrees of the restrictions to finite tests
supply an additional term. This distinction matters because a uniformly
decidable family of sets of size at most one can have undecidable
nonemptiness.

The necessity argument in Theorem~\ref{main:hit} starts from a failed
test. Such a failure certifies that a whole region is empty of selected
points. If the oracle for the hit set can find only finitely many
successive disjoint infinite empty regions, their union can be removed
once and for all. Every remaining infinite test must then hit. For
finite tests one can check all members. Noncomputability therefore
forces an infinite supply of disjoint regions.

The converse must turn oracle information into a computable selection.
It assigns bits of an enumerable set to disjoint regions obtained
from a changing approximation. Discarding a region places a point
in it. Consequently a negative answer about a region certifies that
its assignment will last. The construction also arranges that an
arbitrary test can be resolved using just a finite initial part of
the final assignment. These two features prove equality of degrees.

\subsection{From a Boolean algebra to a set of cycle lengths}

A test on the natural numbers is \emph{ultimately periodic} if beyond
a finite threshold membership depends only on the residue modulo a
fixed positive integer. Write $\mathcal T(U)$ for the field of
restrictions of such tests to $U$, and $\mathrm{Fin}$ for its ideal
of finite members. The following representation realizes a prescribed
effective algebra inside the logic of finite graphs.

\begin{mainthm}[Cycle lengths]\label{main:cycles}
For each nontrivial countable computably presented Boolean algebra
$A$ there is a unary logarithmic-space set $U$ of lengths at least
three such that
\[
                    \mathcal T(U)/\mathrm{Fin}\cong A
\]
with computable translations in both directions. Finiteness of a
restricted test is decidable, with a complete list in the finite case.
For $X=\mathcal G(U)$, both monadic spectra in
Theorem~\ref{main:graph} equal the right side of
Theorem~\ref{main:hit} for this presentation of $A$, with either
membership bound.
\end{mainthm}

The construction reserves the low binary digits of a length for
a finite record of Boolean choices. It makes the odd part of every
fixed modulus divide every sufficiently late length. The two features
together permit a complete analysis of all periodic tests. A growing
finite record is enough because each test reads only a fixed finite
portion of it. A separate time bound on how quickly the records are
produced makes membership easy even when the Boolean operations are
very expensive.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex,
  bx/.style={draw=ink!70,rounded corners=2pt,inner sep=6pt,
             align=center,minimum height=13mm,text width=51mm},
  ar/.style={->,draw=sea,thick}]
\node[bx,fill=mist] (left) at (0,0) {Finite--cofinite algebra\\with named singletons};
\node[bx,fill=mist] (right) at (7,0) {Finite--cofinite algebra\\from a branching tree};
\node[bx] (cl) at (0,-2.2) {Tests on cycles\\of lengths in $U_0$};
\node[bx] (cr) at (7,-2.2) {Tests on cycles\\of lengths in $U_1$};
\node[bx,fill=mist] (sl) at (0,-4.4) {Every c.e. degree};
\node[bx,fill=mist] (sr) at (7,-4.4) {Contains $\mathbf 0'$ and omits\\$\mathbf 0<\mathbf d\leq\deg_T P$};
\draw[ar] (left)--node[left]{\scriptsize lengths} (cl);
\draw[ar] (right)--node[right]{\scriptsize lengths} (cr);
\draw[ar] (cl)--node[left]{\scriptsize selections} (sl);
\draw[ar] (cr)--node[right]{\scriptsize selections} (sr);
\draw[<->,ink,thick] (left)--node[above]{$\cong$}(right);
\draw[<->,ink,thick] (cl)--node[above]{$\cong$}(cr);
\end{tikzpicture}
\caption{The two horizontal isomorphisms are abstract. The upper
pair is obtained from the middle pair by quotienting by finite sets.
The bottom row records degrees obtained by varying the selection,
for a noncomputable low c.e. set $P$.}\label{fig:comparison}
\end{figure}

\subsection{Structural dichotomies}

Instead of constructing sparse sets of lengths, one may start with
a class and ask whether it already contains enough incomparable objects.
A quasi-order is a well-quasi-order, abbreviated wqo, if every infinite
sequence has two terms in increasing order, allowing equality.
For a wqo the complement of a downward closed set has a finite basis.
In an appropriate logic those finitely many obstructions can be written
into the satisfiability question.

\begin{mainthm}[Two structural dichotomies]\label{main:phase}
Consider either of the following settings.
\begin{enumerate}
\item The ambient family is an $\mathrm{MSO}_2$-definable subgraph
ideal. Tests are $\mathrm{MSO}_1$ or $\mathrm{MSO}_2$ sentences.
\item The ambient family is a regular language closed under taking
contiguous factors. Tests are regular languages given by finite
automata. The order is contiguous factor containment.
\end{enumerate}
In each setting, the spectrum on downward closed families with
logarithmic-space membership is $\{\mathbf 0\}$ in the wqo case and
$\mathcal E$ otherwise. The same holds for computable membership.
Under the stated closure promises one can decide the alternative
from the given sentence or automaton.
\end{mainthm}

Theorems~\ref{thm:graph} and~\ref{thm:word} prove this statement.
A single arithmetic argument suffices once one finds a suitable
sequence of shapes and controls its proper subobjects.
In maximum degree two the graph statement has a first-order
counterpart. Theorem~\ref{thm:second} shows that the threshold moves
from the largest cycle length to the second largest. A single long
cycle can test a congruence in monadic logic. In first-order logic
one cycle can specify an exact question and the other can record
how late its answer appears.

Theorem~\ref{main:graph} explains why definability matters. Its second
example, with noncomputable low c.e.~$P$, has neither of the two
spectra in Theorem~\ref{main:phase}. It has decidable ambient
satisfiability without admitting a defining $\mathrm{MSO}_2$ sentence.

\subsection{Relation to earlier work}

In the regular realizability problem a finite automaton is given and
one asks whether it accepts any word in a fixed filter. Rubtsov and
Vyalyi~\cite{g-rr} study universality through encodings of finite
relations. The unary filter case is particularly useful here.
Yamakami and Kato~\cite{g-dissect} study when a regular language
divides an infinite language into two infinite pieces. Our invariant
concerns the oracles that can find an entire sequence of disjoint
infinite pieces, each specified by a test.

Downey, Goncharov and Hirschfeldt~\cite{g-dgh} study the degrees of a
distinguished relation as one varies computable copies of a Boolean
algebra. Bazhenov, Harrison-Trainor and Melnikov~\cite{g-stone}
relate effective categoricity of Stone spaces to that of Boolean
algebras. In our problem one fixes a presentation, varies a computable
selection and measures the degree of its hit set. Then one compares
the resulting spectra for two presentations. Failure of effective
categoricity alone would not show that the spectra differ.

Conidis~\cite{t-conidis} and Cervelle, Gaudelier and Patey~\cite{t-cgp}
study the problem of finding an infinite antichain in a completely
branching tree. The low-oracle avoidance argument is due to the latter
authors. We use its control of the infinite path to keep the isomorphism
type of the Boolean quotient fixed. On the graph side, Ding's
characterization~\cite{p-ding} supplies the structural alternative,
while the word case connects with the work
of~\cite{p-factorial,p-words}. We give the proofs needed here,
including the passage from these alternatives to satisfiability degrees.

To prove Theorem~\ref{main:graph}, combine the degree computation in
Sections~\ref{sec:tests}--\ref{sec:criterion} with the presentations
in Sections~\ref{sec:trees}--\ref{sec:copies}, then apply the length
construction in Section~\ref{sec:realize}. The structural applications
in Section~\ref{sec:phases} can also be read directly after the
finite-word and order preliminaries of Section~\ref{sec:realize}.
Section~\ref{sec:questions} records the boundaries of the results.

\section{Effective tests and selections}\label{sec:tests}

The finite members of a family of tests let us ask about individual
objects. The infinite members can accommodate witnesses whose sizes
have no prescribed computable bound in terms of the question being
asked. To distinguish these roles we keep track of the information
available about the finite members, including the difference between
recognizing a finite set and finding its last element.

\subsection{Computability conventions}

We use $\mathbb N=\{0,1,\ldots\}$. Fix effective encodings of tuples,
finite sets and programs by natural numbers. A set is \emph{computable}
if an algorithm decides membership on every input. It is
\emph{computably enumerable}, or \emph{c.e.}, if an algorithm
enumerates its members, possibly with repetition. Equivalently, a
program halts on precisely the members. For one implication wait for
the given input in the enumeration. For the other, at stage $s$ run
the program for $s$ steps on each input less than $s$ and output the
inputs on which it has halted. In particular, any c.e. set $D$ admits
a uniformly computable sequence of finite sets
\[
 D_0\subseteq D_1\subseteq\cdots,\qquad D=\bigcup_{s\geq 0}D_s .
\]
We can list all c.e. sets as $W_0,W_1,\ldots$ by using the program
codes in this construction. Write $W_{e,s}$ for the finite
approximation obtained for program $e$ by stage $s$.

An oracle program may ask membership questions of an auxiliary set
$X$ and receive both positive and negative answers \cite{b-turing}.
We write $\Phi_e^X(x)$ for its possibly undefined output. We use
$Y\leq_T X$ if some such program computes the characteristic function
of $Y$ on all inputs, and $Y\equiv_T X$ if each set computes the
other. The equivalence class $\deg_T X$ is the \emph{Turing degree}
of $X$. A degree computes a function if one, equivalently every,
representative can compute it. These conventions apply to infinite
sequences by viewing their entries as the values of a function.
A degree is c.e. if it has a c.e. representative. The least degree
$\mathbf 0$ consists of the computable sets.

The \emph{jump} of $X$ is $X'=\{e:\Phi_e^X(e)\text{ halts}\}$.
It decides whether a specified search with oracle $X$ ever succeeds.
Compile a program that ignores its input and halts upon success, and
query its index. Simulating an oracle by a reduction thus shows that
$X\leq_T Y$ implies $X'\leq_T Y'$. Also $X\leq_T X'$ by searching
for a positive response to a single question. Strictness follows by
diagonalization. A decision procedure for $X'$ using $X$ would allow
an oracle program to halt on input $e$ exactly when $e\notin X'$.
Taking $e$ to be this program's own index gives a contradiction.
We write $\mathbf 0'=\deg_T\varnothing'$. It is the greatest c.e.
degree, since $\varnothing'$ itself is c.e. and a membership search
in any c.e. set can be submitted to it. A set $P$ is \emph{low} if
$P'\equiv_T\varnothing'$. A low set cannot compute $\varnothing'$,
by monotonicity and strictness of the jump.

\begin{lemma}[Limit lemma, cf.\ Shoenfield \cite{b-shoenfield}]\label{lem:b-limit}
A total function $f$ is computable from $\varnothing'$ if and only
if there is a total computable function $g$ such that
$f(x)=\lim_s g(x,s)$ for every $x$, with a discrete range.
\end{lemma}

\begin{proof}
In the forward direction replace the oracle by its finite stage
approximation and run for $s$ steps, returning a default value on
timeout. The true computation on $x$ makes only finitely many queries.
Once all its positive answers have appeared, its negative answers
are also correct, since the approximation is from below. The computation
is therefore reproduced at every sufficiently large stage. Conversely,
given $x$ and $s$, ask $\varnothing'$ whether a search for $t>s$
with $g(x,t)\ne g(x,s)$ will succeed. The first $s$ for which the
answer is negative supplies the desired value.
\end{proof}

We also need a bound on agreement in a more specific situation.
Suppose $D$ is c.e.\ and $\Phi^D$ is total. Given $j$, an oracle for
$D$ can find a stage beyond which the computations on all inputs
$i\leq j$ with oracle $D_s$ and time bound $s$ give their true
outputs. Run the finitely many true computations, record the positive
queries, and wait until all of them belong to $D_s$. Increase $s$
if necessary to exceed $j$ and every running time. The same computation
paths are followed from then on. This bound uses $D$ itself, whereas
a bound on the last change in an arbitrary convergent computable
approximation may require the halting oracle.

\subsection{The tests and their quotient}

\begin{definition}\label{def:b-tests}
Fix a computable domain $U\subseteq\mathbb N$. A family of tests
$(T_i)_{i\in\mathbb N}$ consists of subsets of $U$ with the following
effective data.
\begin{enumerate}
\item A single algorithm decides $x\in T_i$ from $i,x$.
\item There are codes for the constants $\varnothing,U$, computable
operations on codes for union, intersection and complement relative
to $U$, and a computable code for $\{x\}$ given $x\in U$.
\item A decision procedure on codes tells whether $T_i$ is finite.
\end{enumerate}
We say that the family admits \emph{finite extraction} if, on a code
for a finite test, one can also compute a complete finite list of its
members and halt.
\end{definition}

The same subset may have many codes. We use set operations on named
tests to denote the corresponding effective operations on their codes.
In particular, the difference of a test and an explicitly given finite
subset of $U$ has a computable code. There is no assumption about the
complexity of finding these codes. In applications a test is often
the trace of a query on an indexed family of objects, and we use
the terms trace and test interchangeably.

For a computable \emph{selection} $S\subseteq U$ define
\[
 H_S=\{i:T_i\cap S\ne\varnothing\},\qquad
 F_S=\{i:T_i\text{ is finite and }T_i\cap S\ne\varnothing\}.
\]
The set $H_S$ is c.e.\ by a search for a witness. We have
$F_S\leq_T H_S$ by the finiteness procedure, and $F_S$ is c.e.\ as
well. Under finite extraction $F_S$ is computable for every computable
$S$. Even without extraction, a finite list \emph{known to contain}
all members of a given finite test suffices, since the membership
predicate can remove extraneous entries.

Write $A$ for the Boolean algebra obtained by identifying tests whose
symmetric difference is finite. Indeed a change on finitely many
points in either argument of a Boolean operation affects the result
only on the union of those finite sets. Equality in $A$ is decidable
on codes by applying the finiteness procedure to the symmetric
difference. Thus $A$ has a computable presentation, for instance by
taking the least code equivalent to each given code. Write $[T_i]$
for the element represented by $T_i$. The bottom element is the
class of the finite tests. When $U$ is finite the entire algebra
has one element, a case we allow.

Write $\mathcal D(A)$ for the collection of infinite sequences of
codes representing pairwise disjoint nonzero elements of $A$. In
terms of a function $f:\mathbb N\to\mathbb N$, the conditions are
\[
 |T_{f(i)}|=\infty,\qquad
 |T_{f(i)}\cap T_{f(j)}|<\infty \quad (i\ne j).
\]
Any finite initial segment can be checked for these conditions
effectively. Given a sequence satisfying them, the tests
\[
 T_{f(i)}\setminus\bigcup_{k<i}T_{f(k)}
\]
are literally disjoint and still infinite. This conversion takes
only the oracle needed to compute $f$. The quotient therefore keeps
exactly the disjointness information needed for choosing infinitely
many infinite regions.

\begin{example}\label{ex:b-periods}
Take $U=\mathbb N$ and all ultimately periodic tests, with a code
giving a threshold, a positive period, the initial truth table and
the accepted residues on the tail. Boolean operations use a common
threshold and a common multiple of the periods. Finiteness means
that no tail residue is accepted, in which case the initial table
suffices for extraction. The tests
\[
 \{x:x\equiv 2^i\bmod 2^{i+1}\},\qquad i\geq 0,
\]
give a computable member of $\mathcal D(A)$. Restricting all these
tests to a sparse computable domain can destroy this property.
For example, on $U=\{n!:n\geq 2\}$ every ultimately periodic test
is eventually constant along the displayed sequence, because every
fixed period divides all sufficiently large factorials. One can
compute a cutoff from the period and the threshold. The resulting
quotient has just two elements.
\end{example}

\section{Classification of hit degrees}\label{sec:criterion}

Fix a family as in Definition~\ref{def:b-tests}. Define its two spectra
\begin{align*}
 \mathcal H &=\{\deg_T H_S:S\subseteq U\text{ computable}\},\\
 \mathcal F &=\{\deg_T F_S:S\subseteq U\text{ computable}\}.
\end{align*}
Both contain $\mathbf 0$, witnessed by the empty selection. Define
also
\[
 \mathcal C(A)=\{\mathbf d:\mathbf d\text{ is c.e.\ and computes a
 member of }\mathcal D(A)\}.
\]
The set $\mathcal C(A)$ is upward closed within the c.e. degrees,
since a stronger oracle can simulate the computations of a weaker one.

\begin{theorem}\label{thm:criterion}
For every such family,
\[
 \mathcal H=\mathcal F\cup\mathcal C(A).
\]
In particular, under finite extraction the spectrum is
$\{\mathbf 0\}\cup\mathcal C(A)$.
\end{theorem}

The union here is literal. Information carried by the finite tests
can itself be realized as the entire hit degree of a suitable
selection. If infinite tests add enough information to raise the
degree for a fixed selection, the resulting degree computes a
disjoint sequence in the quotient. The converse requires realizing
a degree from such a sequence even when we cannot compute any
disjoint sequence without an oracle.

\subsection{Necessity}

Fix computable $S$. With oracle $H_S$ repeatedly seek infinite
tests missed by $S$, maintaining a finite union $V$ of already
chosen tests, initially empty. At each step search for an index $i$
with $i\notin H_S$ and $T_i\setminus V$ infinite. On success output
the code of $T_i\setminus V$ and adjoin this difference to $V$.
All conditions in a single trial are decidable with the oracle.
Success at every step produces a sequence of disjoint infinite tests
computable from $H_S$.

Suppose instead that one search runs forever. Fix the resulting
code for $V$ as a constant in a reduction. For input $j$ let
$Q=T_j\setminus V$. Since $V$ misses $S$, the tests $Q$ and $T_j$
give identical hit answers. An infinite $Q$ guarantees a positive
answer, for otherwise $j$ would qualify in the unsuccessful search.
For finite $Q$ ask $F_S$ about the code of $Q$. This proves
$H_S\leq_T F_S$ and hence equality of the degrees. The argument
makes no demand for an algorithm to recognize a failed search.

\subsection{Realizing the information in finite tests}

To prove $\mathcal F\subseteq\mathcal H$, fix a computable $S$.
We construct a computable auxiliary set $B\subseteq U$ meeting
every infinite test. The extra condition on $B$ is that its
intersection with any finite test is effectively listable even
if the finite test itself is not.

Process $T_i$ at stage $i$. If it is finite, forbid all its members
for future stages by saving its code. If it is infinite, choose a
member larger than $i$ and all previously chosen points that belongs
to none of the forbidden tests. This search terminates since only
finitely many finite tests have been forbidden so far. Let $B$ consist
of the chosen points. To decide $x\in B$, replay the construction
through stage $x$. Later stages can only choose larger points.

For finite $T_i$, the list $L=T_i\cap B$ can be obtained by checking
the points chosen before stage $i$. A query to $H_{S\cup B}$ is
positive for every infinite test. On a finite test, answer positively
if $L$ is nonempty and otherwise consult $F_S$. In the other direction
reject infinite tests when computing $F_S$. For finite $T_i$, first
check whether any member of $L$ belongs to $S$. If none does, ask
$H_{S\cup B}$ about $T_i\setminus L$, which is disjoint from $B$.
The two procedures give $H_{S\cup B}\equiv_T F_S$.

\subsection{Realizing a degree that computes a disjoint sequence}

Take a c.e. set $D$ and a program $\Phi$ such that $\Phi^D$ is a
member of $\mathcal D(A)$. We build a computable selection $S$ with
$H_S\equiv_T D$. There are two difficulties. First, the sequence
giving us room to encode $D$ can itself depend on $D$. We must use
temporary guesses while keeping the final selection computable.
Second, a query can meet many regions reserved for encoding separate
bits. Resolving that query by asking about every such bit could
require infinitely many calls to $D$.

To address the first difficulty, each guess for input $i$ will have
its own reserved test. We make a discarded guess recognizable in the
following limited sense. Its test will certainly meet $S$, so an
oracle reporting a negative answer certifies a permanent guess.
For the second difficulty, we handle query $T_j$ at the moment we
reserve the region for input $j$. We then need to account for at
most $j$ earlier regions. We prevent all later choices from changing
the answer on certain finite pieces, even though we cannot list those
pieces.

\paragraph{Stage data.}
At stage $s$ run $\Phi^{D_s}(i)$ for $s$ steps on all $i<s$. Use
the longest prefix, beginning at input zero, of convergent outputs
which name infinite tests with pairwise finite intersections. This
prefix can be empty. The finite checks use the decision procedure
for finiteness and no extraction. Each fixed initial segment of true
outputs eventually appears and stays correct. With oracle $D$ a
stage from which this holds through any specified input $j$ can be
found by the agreement argument in Section~\ref{sec:tests}.

For each input $i$ in the current prefix maintain a row consisting
of the original output code and a reserved test $R_i$ contained in
its named test. We distinguish successive installations of the same
row even when an old code recurs. Start with no rows, no selected
points and an empty list of forbidden finite tests. To forbid a
finite test, append its code permanently to the list. This constrains
future placements only. To place a point in a specified infinite
test, choose a member exceeding the stage number and all previous
placements and avoiding every forbidden test. A finite union of
finite sets cannot prevent this search from succeeding. All points
placed, and only those points, belong to $S$.

\paragraph{Actions at stage $s$.}
Perform the following operations in order.
\begin{enumerate}
\item Retain the longest common prefix of the installed original
codes and the new prefix, comparing numerical codes. Place one
point in the reserved test of each remaining old row and cancel
all these rows.
\item Install the missing rows of the new prefix in increasing order.
Just before installing row $i$ form
\[
 E_i=T_i\setminus\bigcup_{k<i}R_k .
\]
Place a point in $E_i$ if it is infinite, and otherwise forbid
$E_i$. For every $k<i$ for which $T_i\cap R_k$ is finite, forbid
that intersection as well. Now let $G_i$ be the test named by the
new original code for input $i$, and let $L$ be the finite set of
points placed so far, including the possible placement in $E_i$.
Reserve
\[
 R_i=G_i\setminus\left(L\cup\bigcup_{k<i}R_k\right).
\]
This has an effective code by the singleton and Boolean operations.
\item For each installed row $i$ with $i\in D_s$, place a point
in $R_i$. For each such row with $i\in D_s$, also place one point
in each infinite intersection
$R_i\cap T_j$ for $j\leq s$.
\end{enumerate}

\paragraph{Verification of the construction.}
At installation $G_i$ meets every earlier $G_k$ in a finite set by
the prefix check. Since $R_k\subseteq G_k$, the removed portion of
$G_i$ is finite. Thus each reserved test is infinite. The installed
tests $R_i$ are pairwise disjoint and every requested placement is
in an infinite test. Inductively each stage finishes using only
computable operations. Replaying through stage $x$ decides $x\in S$,
as in the construction of $B$.

At installation a reserved test contains no point already placed.
While the row is retained and its index has not entered $D$, no
placement enters that test. Indeed, canceled rows are disjoint from
the retained ones, new rows handle their outside pieces $E_i$ away
from all earlier reservations, and placements for indices in $D_s$
stay within their own disjoint regions. In particular, an installation
has a negative final hit answer precisely when it is never canceled
and its index never enters $D$. Cancellation gives a positive answer
by the first action, and a permanent row whose index enters $D$ gets
a point by the third action.

\paragraph{Computing $D$ from $H_S$.}
On input $i$ follow the installations of row $i$, asking $H_S$
about the reserved test at each installation. A negative answer
settles $i\notin D$. On a positive answer wait for entry into $D$
or cancellation of the row. Return yes on entry and try the next
installation on cancellation. The alternatives can be monitored
from the computable enumeration and the construction, including
events that already occurred. A positive answer cannot leave both
events absent forever. Stabilization through input $i$ guarantees
a final installation after finitely many cancellations, so this
procedure terminates.

\paragraph{Computing $H_S$ from $D$.}
Given $j$, find the agreement bound through $j$ and replay the
construction through that stage. The current installation of row
$j$ is permanent. At the time it was installed, all earlier rows
already had their final reservations, since canceling any one of
them would have canceled row $j$ as well.

Use the partition of $T_j$ into $E_j$ and the pieces
$T_j\cap R_i$ for $i<j$ at this installation. If $E_j$ is infinite
it received a point immediately. An infinite piece in an earlier
region $R_i$ with $i\in D$ eventually receives a point by the third
action at a stage at least $j$ with $i\in D_s$. These cases are
decidable with $D$ and give positive answers. The earlier regions
with $i\notin D$ remain empty of selected points. All remaining
pieces are finite and were forbidden at the installation of row $j$.
Thus in the absence of either positive case it suffices to inspect
the finite placement history through this installation for a member
of $T_j$. No later point can change a negative answer.

This proves $\mathcal C(A)\subseteq\mathcal H$ and completes the
proof of Theorem~\ref{thm:criterion}. The permanent prohibitions
are what permit the final reduction to use a finite history in
place of finite extraction.

\subsection{When every c.e. degree occurs}

There is an apparent gap between two sufficient sources of disjoint
sequences. A computable sequence works simultaneously for all c.e.
degrees. It might seem less demanding to allow a different sequence
for each nonzero c.e. degree, using that degree as an oracle. The next
argument closes this gap. We give it for a general decidable condition
on finite prefixes. This formulation isolates the role of the
effectivity hypothesis on the quotient.

\begin{lemma}\label{lem:b-avoid}
There exists a noncomputable low c.e. set. Moreover, given a
computable prefix-closed set $V$ of finite strings of natural numbers
with no computable infinite path, one can choose such a set $P$ so
that no function computable from $P$ is an infinite path through $V$.
\end{lemma}

\begin{proof}
An infinite path is a total function all of whose finite initial
segments are in $V$. For the first assertion one may take $V$ to
consist of the empty string alone. For the general assertion we
construct a simple set in the sense of Post \cite{b-post}, using
finite injury as in the priority method of Friedberg
\cite{b-friedberg}. Simplicity means that $P$ is c.e., that its
complement is infinite, and that its complement has no infinite c.e.
subset.

Arrange the following requirements in the order
$R_0,L_0,M_0,R_1,L_1,M_1,\ldots$, earlier requirements having
higher priority.
\begin{itemize}
\item $R_e$ prevents $\Phi_e^P$ from being a path through $V$.
\item $L_e$ produces an eventually correct binary guess as to whether
$\Phi_e^P(e)$ halts.
\item $M_e$ ensures $W_e\cap P\ne\varnothing$ if $W_e$ is infinite.
\end{itemize}
Only the $M_e$ enumerate numbers into $P$. An $R_e$ or $L_e$ can
impose a restraint, a bound below which lower priority requirements
are forbidden to change the current oracle. A bound larger than every
question in a finite computation protects its entire computation
path. A higher priority enumeration can invalidate this protection.
Whenever such an enumeration occurs, reset all lower priority
restraints to zero, erase lower priority records, and set all lower
priority convergence guesses to zero. The fact that $M_e$ has already
met its objective is permanent.

Start with $P$ empty, records and restraints zero, and guesses zero.
At stage $s$ visit the first $s$ requirements in priority order.
All oracle simulations at a visit use the finite contents of $P$
at that moment and a bound of $s$ steps per input.
\begin{enumerate}
\item For $R_e$ find the longest initial segment of length at most $s$
whose computations all converge within the bound and give a string
in $V$. Use length zero if there is none. When this length exceeds
the previous record, save the length and increase the restraint, if
necessary, to protect every oracle query used by this prefix.
\item For $L_e$ with guess zero, simulate $\Phi_e^P(e)$. If it halts
within the bound, set the guess to one and protect the computation
by a restraint. Leave a positive guess undisturbed until a reset.
\item For $M_e$ check whether $W_{e,s}$ already meets the current
$P$. If so the objective has been met. Otherwise, if possible,
enumerate into $P$ a member of $W_{e,s}$ larger than $2e$ and every
higher priority restraint, and perform the resets specified above.
\end{enumerate}

Each $M_e$ enumerates at most one number. Thus each fixed requirement
is reset only finitely often, regardless of how large the restraints
become. After its final reset, every record prefix protected by
$R_e$ persists. If its record lengths were unbounded we would obtain
a computable path through $V$. Fix a stage after all higher priority
enumerations and simulate the construction from the beginning.
To compute position $i$, wait beyond that stage for a new record
of length greater than $i$ and use its output at $i$. Protected
computations agree across records, so this gives a total computable
function with every prefix in $V$. This is impossible. Hence the
restraint stabilizes. Were $\Phi_e^P$ a path, each of its finite
prefixes would eventually be reproduced in the stage simulations
by convergence of the oracle on finitely many queried bits. The
record would then be unbounded. This proves $R_e$.

Each $L_e$ protects at most one computation after its final reset.
A protected positive answer then remains correct. Conversely, actual
convergence with the final oracle must eventually be seen if the
guess stays zero. The guesses at the ends of stages therefore give
a computable approximation converging to the characteristic function
of $P'$. Lemma~\ref{lem:b-limit} implies $P'\leq_T\varnothing'$,
and the opposite reduction holds by monotonicity. All higher priority
restraints for each $M_e$ now have finite final values. If $W_e$ is
infinite and still disjoint from $P$, a sufficiently large member
eventually becomes available, proving $M_e$.

Finally, among $0,\ldots,2m$ at most $m$ numbers can be enumerated,
since only $M_e$ with $e<m$ may act there. The complement is infinite.
It cannot be c.e., since it would then be one of the infinite sets
met by $P$. This proves both simplicity and noncomputability.
\end{proof}

\begin{corollary}\label{cor:b-full}
Assume finite extraction.
\begin{enumerate}
\item The spectrum is trivial if and only if $A$ is finite.
If $A$ is infinite it contains enough disjoint elements for
$\mathbf 0'$ to occur in the spectrum.
\item The spectrum contains every c.e. degree if and only if
$\mathcal D(A)$ has a computable member. Otherwise a nonzero low
c.e. degree and all nonzero degrees below it are absent.
\end{enumerate}
\end{corollary}

\begin{proof}
A finite algebra has no infinite disjoint sequence of nonzero
elements. In an infinite algebra an atom is a nonzero element with
no strictly smaller nonzero element. The halting oracle recognizes
atoms because searching for a proper nonzero subelement is effective.
If there are infinitely many atoms, list distinct ones using this
oracle. If there are finitely many, fix their join as a constant,
taking the empty join to be zero. Its complement is nonzero, since
otherwise every element would be a join of some of these finitely
many atoms. Below this complement every nonzero element can be split
effectively by searching for a strictly smaller nonzero element and
taking the relative complement. Output one part and repeat on the
other. In both cases Theorem~\ref{thm:criterion} applies.

For the second assertion apply Lemma~\ref{lem:b-avoid} to the
computable tree of all finite lists of pairwise disjoint nonzero
elements, represented by test codes. Its paths are precisely the
members of $\mathcal D(A)$. If there is no computable path, the
degree given by the lemma cannot compute one, and neither can any
weaker degree. Conversely a computable path can be used by every
degree. Apply Theorem~\ref{thm:criterion} again.
\end{proof}

\subsection{The cost of failing to extract finite tests}

\begin{example}\label{ex:b-noextract}
Let $D$ be a low noncomputable c.e. set from
Lemma~\ref{lem:b-avoid}. On $U=\mathbb N$ take the singleton
predicates and, for each $x$, the test
\[
 J_x=\{s:x\in D_s\text{ and }x\notin D_t\text{ for all }t<s\}.
\]
Use finite Boolean expressions in these generators as test codes.
Membership is decidable by bounded simulation. Each generator has
at most one point. Outside the finite union of the generators in
an expression, its truth value is the result of substituting false
for every generator. This decides whether the test is finite or
cofinite and gives a two-element quotient. Finite extraction would
decide $D$ by checking whether $J_x$ has any members.

For $S=U$, the queries $J_x$ compute $D$ from hits. In fact
$H_S\leq_T D$ for every fixed computable $S$. With oracle $D$ list
each generator in the input expression by finding the first entry
stage when a positive answer warrants such a search. This gives a
finite table of exceptions to the constant value outside their union.
If $S$ is infinite, every cofinite test meets it and the table
resolves all finite tests. If $S$ is finite, its list can be built
into the decision procedure. Thus the spectrum has greatest element
$\deg_T D$, strictly between $\mathbf 0$ and $\mathbf 0'$. Even
upward closure of the nonzero part can fail under the weaker
hypothesis of decidable finiteness.
\end{example}

\subsection{Realizing the degrees in logarithmic space}

The construction of a computable selection used arbitrary computable
procedures on test codes. The size of these computations need bear
no relation to the sizes of the inputs of the intended membership
algorithm. We can still impose a space bound by delaying the selection
of each point until its numerical value is large enough to support
the computation that requested it.

\begin{theorem}\label{thm:clock}
Assume Definition~\ref{def:b-tests}. Suppose $U$ is decidable in
deterministic logarithmic space on unary inputs and there is an
effective procedure compiling each $T_i$ into an ultimately periodic
test on $\mathbb N$ agreeing with $T_i$ on $U$. Then
Theorem~\ref{thm:criterion} holds with the selections in both
$\mathcal H$ and $\mathcal F$ restricted to deterministic logarithmic
space on unary inputs. In particular, under finite extraction the
entire computable spectrum is attained with this space bound.
\end{theorem}

\begin{proof}
Use a read-only input $1^t$ and charge all work storage against
$O(\log(t+2))$. The compiler produces an explicit finite initial
table, threshold, positive period and table of accepted residues,
with no bound on compilation time or on the length of the result.
In both constructions every request for a point is made on an
infinite test. Include the current finite list of exclusions in
the request by Boolean operations on codes, subtracting the forbidden
tests before compiling. The resulting test remains infinite.

Run the generating algorithm on an unbounded sequence of ticks
$u=1,2,\ldots$, independently of any eventual input length. In
ordinary operation the algorithm is a fixed deterministic machine
on a sequential work tape over a fixed finite alphabet. Each tick
takes one transition, except that a transition requiring more than
$\lceil\log_2(u+2)\rceil$ tape cells is postponed until the cap
permits it. Each logical stage takes at least one ordinary transition.
All computations on codes, simulations and compilation occur in
ordinary operation. Any particular finite computation eventually
finishes since the cap tends to infinity.

After compiling a request the machine enters a waiting state. At
each waiting tick test whether $u$ exceeds the logical stage, belongs
to $U$ and satisfies the compiled predicate. The first successful
tick emits $u$ and ends the wait. No other point is emitted at that
tick. Save $u$ in a separate binary register and copy it to ordinary
storage before the next request, allowing the ordinary tape to grow
under the same cap. The register is retained while this copy takes
place. An infinite requested test contains arbitrarily large members,
so waiting always terminates. Distinct emissions are strictly
increasing. Induction over the finite actions at each logical stage
shows that the delayed process completes every stage.

The constructions use only the size and freshness conditions on
placements and the fact that each finite stage can be replayed
effectively. The delayed process retains these properties. In
particular the oracle computation that determines a final row
installation may replay as many ticks as needed to finish the
specified logical stage. That oracle computation is separate from
the membership algorithm.

On input $1^t$, replay exactly the first $t$ ticks, accepting when
tick $t$ emits, and reject for $t=0$. The replay keeps counters for
$t$ and $u$, the capped tape and its head position, and the register
for the last output. At a waiting tick simulate the domain algorithm
on a virtual unary input of length $u$ by storing its head position.
Read the compiled tables on the paused ordinary tape, using binary
arithmetic for the threshold and residue checks. All these tests
use reusable $O(\log(t+2))$ space. The simulation counts a complete
waiting test as one tick regardless of the number of elementary
steps in it. Each waiting test terminates, and the ordinary machine
is paused throughout it. Thus the first $t$ ticks are identical
for every replay of length at least $t$.

This gives a logarithmic-space selection in the construction from
a disjoint sequence and a logarithmic-space auxiliary set $B$ in
the construction for finite tests. In the latter case take any
logarithmic-space $S$ and decide $S\cup B$ by running the two
membership procedures in succession. The necessity argument only
required computable membership and so still applies.
\end{proof}

\section{Disjoint tests and antichains in trees}\label{sec:trees}

The criterion of Theorem~\ref{thm:criterion} separates the contribution of
finite tests from the ability to find disjoint elements of the quotient
algebra \(A\). In this section we study the latter problem. There is a
useful distinction even for the algebra of finite and cofinite subsets of
\(\mathbb N\). Its singleton atoms form an infinite disjoint family. A
presentation can make it difficult to name \emph{any} infinite disjoint
family, even when one is free to use elements that are unions of arbitrarily
many atoms. To control that freedom we represent the algebra by the
successive refinements of a finite partition.

\subsection{Two representations of the same choice problem}

Write \(2^{<\mathbb N}\) for the finite binary strings, ordered by the
prefix relation \(\preceq\), including equality. We use a fixed computable
coding by natural numbers with computable inverse. A tree is a nonempty
prefix-closed subset of these strings. It is \emph{completely branching}
if each node has either both immediate successors or neither. A node with
no successors in a given tree is a leaf of that tree. It is important to
specify the tree here, since a leaf of a finite approximation may acquire
children later. By a path we mean an infinite binary sequence all of whose
finite prefixes belong to the tree.

The tree antichain theorem of Conidis \cite{t-conidis} concerns the
existence of infinitely many pairwise incomparable nodes. We use the
computability formulation of \cite[Definition~2.4]{t-cgp}. An instance
of \(\mathsf{TAC}\) is an infinite completely branching c.e.\ binary
tree \(T\), and a solution is an infinite antichain in \(T\).
The enumeration of the tree need not decide membership. This point is
essential in the one-path construction below.

For a computable Boolean algebra \(A\), let \(\mathcal D(A)\) denote
the sequences \((b_i)_{i\in\mathbb N}\) of nonzero elements satisfying
\(b_i\wedge b_j=0\) whenever \(i\ne j\). A computable presentation
supplies equality, the constants and the Boolean operations effectively.
Decidable equivalence of names suffices throughout. A sequence gives a
name on each input. For an antichain, an injective enumeration is as good
as a characteristic function for the question of which oracles can
produce a solution. From the enumeration, keep a term and then wait for
a strictly larger numerical code, repeating forever. The range of the
resulting subsequence is decidable in the enumerating oracle by waiting
until the code reaches or passes the input. Passing to this subsequence
can change the antichain but preserves the property required of it.

\begin{proposition}\label{prop:t-represent}
From an infinite computable Boolean algebra one can construct an instance
of \(\mathsf{TAC}\) such that a solution and a member of
\(\mathcal D(A)\) can each be computed from the other, in the sense of
uniform procedures taking any solution of one problem to some solution
of the other. Conversely every instance of \(\mathsf{TAC}\) admits such
a representation by an infinite computable Boolean algebra.
\end{proposition}

\begin{proof}
List the elements of \(A\) as \(a_0,a_1,\ldots\), allowing repetitions.
Begin with the empty string carrying label \(1\). At step \(s\) examine
the leaves present at the start of the step. For each label \(b\) form
\[
              b\wedge a_s,\qquad b\wedge\neg a_s.
\]
When both elements are nonzero, add the two children with these labels
in this order. Otherwise keep the leaf. All old nodes retain their labels.
Induction on the steps gives three properties. The current leaves form
a partition of \(1\) into nonzero elements. Each element considered so far
is a join of current leaf labels. Finally, the label of each node is the
join of the labels of its current leaf descendants, counting the node
itself when it is a leaf. For the second property the new partition
separates \(a_s\) from its complement, and every earlier representation
persists by replacing split labels with their two pieces.

If only finitely many nodes ever appeared, every element would be a
union of cells of one finite partition, contradicting infinitude of
\(A\). This gives the required c.e.\ tree. The labels of incomparable
nodes are disjoint because the first divergence of the two strings puts
them below opposite sides of a split. A label can be recovered on any
promised node by waiting for that node to appear. In the other direction,
given a nonzero \(b_i\), run the construction until \(b_i\) occurs
in the list of processed elements. Choose any current leaf whose label
lies below \(b_i\). Such a leaf exists by the partition property. Leaves
chosen at different stages could in general be comparable, but here
comparability would give a nonzero label below two disjoint elements.
Thus the chosen nodes are an infinite antichain.

Conversely, from an enumeration of \(T\) build nested finite trees,
starting with the root. Add a sibling pair once both members have been
seen and their parent has been added. Process pending pairs fairly,
for instance by scanning all pairs seen through the current stage in
increasing order of depth. Every node of \(T\) appears, by induction
on its length and complete branching. At each stage take the Boolean
algebra of all subsets of the finite set of current leaves. A subset
at an earlier stage translates forward by replacing each included leaf
by all its later leaf descendants. These maps are injective and preserve
unions and complements since the descendant sets partition the new
leaves into nonempty parts.

Use a stage and a subset of its leaves as a name. Two names can be compared
at the later of their stages, and any Boolean operation can be evaluated
there. If distinct names are required, keep a name precisely when no
smaller valid code names the same element. This is a finite check, and
one can reduce any valid name to its least equivalent by bounded search.
The resulting algebra is infinite because each split increases the size
of the finite partition. A node names the element represented by its
descendants, which can first be recorded at the stage of its introduction.
Incomparable nodes again have disjoint nonzero labels. Given a name
for a nonzero element, select a leaf from its nonempty representing subset.
The comparability argument from the first construction now applies
verbatim.
\end{proof}

Neither translation asks whether a particular node will remain a leaf.
In particular the computability of equality in the algebra built from
\(T\) involves only two finite stages. Deciding which elements are atoms
would in general require information about every later stage. This is
the reason for using disjoint sequences as the problem to translate.

\subsection{Avoiding one low oracle}

The avoidance theorem we need comes from the proof of
Cervelle, Gaudelier and Patey \cite[Theorem~5.1, Lemma~5.2 and
Corollary~5.3]{t-cgp}. We give the details because the number of paths
will determine the isomorphism type of the algebra. We first explain why
their method already gives the required control.

For a string \(v\) write
\[
                 T_v=\{w\in T:v\preceq w\}.
\]
In their construction each set on a prescribed list of infinite sets
has a member outside the tree or a member \(v\) for which \(T_v\)
contains all but finitely many nodes of \(T\). For the list used to
avoid a low oracle, this conclusion implies uniqueness of the path.
Indeed, every infinite \(T_u\) is c.e., so contains an infinite
computable subset obtained by taking increasing codes. That subset
appears on the list. All its members belong to \(T\), so some
\(v\succeq u\) has \(T_v\) cofinite in \(T\). In particular \(T_u\)
is cofinite in \(T\). Two different paths would give disjoint infinite
sets of this form at the first level where they differ. Existence of a
path follows by choosing at each step a child with infinitely many
descendants. This argument uses finite branching and makes no claim
that the choices can be computed.

We present a version of the construction that makes the increasing
depth visible at each stage. As in \cite{t-cgp}, the oracle enters the
choice of a computable approximation to a list of sets. The tree itself
will be enumerated without an oracle.

\begin{lemma}\label{lem:t-list}
Let \(P\) be low. There is a total computable binary-valued function
\(g(e,x,s)\) for which the sets
\[
                  B_e=\{x:\lim_s g(e,x,s)=1\}
\]
are all infinite, every displayed limit exists, and every infinite
\(P\)-computable set is one of the \(B_e\).
\end{lemma}

\begin{proof}
For each \(e,x\), consider the conjunction of the two conditions
\[
  (\forall y\leq x)\ \Phi_e^P(y)\mathord\downarrow,
  \qquad
  (\exists z>x)\ \Phi_e^P(z)=1 .
\]
An oracle for \(P'\) decides the conjunction. A search runs the
finitely many initial computations in parallel with a dovetailed search
for \(z\), and halts once both conditions have been verified. When the
conjunction holds, put \(x\) in \(B_e\) exactly if \(\Phi_e^P(x)=1\).
When it fails, put \(x\) in \(B_e\) unconditionally. The resulting
membership function is uniformly computable in \(P'\), since \(P'\)
also computes \(P\).

If the program is total and has infinitely many inputs with output \(1\),
we preserve precisely those inputs. In particular we preserve every
total characteristic function of an infinite set. If the program is
partial, the first undefined computation makes the first condition fail
for all sufficiently large \(x\). If the inputs with output \(1\) form
a finite set, the same holds for the second condition. In either event
\(B_e\) is cofinite. Now \(P'\leq_T\varnothing'\), so applying
Lemma~\ref{lem:b-limit} to the uniform membership function on pairs
gives the required approximation.
\end{proof}

\begin{theorem}[Low-oracle avoidance with one path]\label{thm:avoid}
For every low \(P\) there exists an infinite completely branching c.e.\
binary tree with exactly one path and no \(P\)-computable infinite
antichain.
\end{theorem}

\begin{proof}
Use Lemma~\ref{lem:t-list} with strings identified with their codes.
Initially the tree consists of the root. Keep every node once added.
At stage \(s\) start again at the root and carry out substages
\(e=0,\ldots,s\). At any substage let \(v\) be its incoming node and
let \(T^*\) be the finite tree as it stands at that instant, including
earlier changes in the same stage.

Among strings \(w\) of code \(x<s\) with \(g(e,x,s)=1\), consider
those satisfying
\[
                   w\notin T^* \quad\text{or}\quad v\preceq w.
\]
Take the least eligible code if there is one. If the chosen string
belongs to \(T^*\), set \(u=w\). In every other case, including no
eligible code, set \(u=v\). Add both children of \(u\) if absent.
Pass \(u0\), the child obtained by adjoining bit zero, to the next
substage. The last substage also performs the child step.

All operations are finite and effective. The node \(u\) always belongs
to the current tree and extends \(v\). Every addition preserves prefix
closure and complete branching. Each passage to the next substage
increases depth strictly. Consequently stage \(s\) ends with a node of
depth at least \(s+1\), and the union \(T\) is infinite.

We verify by induction on \(e\) that the incoming node eventually has
a fixed value \(v_e\) and \(T\setminus T_{v_e}\) is finite. For
\(e=0\) the node is always the root. Suppose the claim holds for \(e\).
In the final tree the ineligible strings for this fixed incoming node
form exactly \(T\setminus T_{v_e}\). As \(B_e\) is infinite it has a
least coded member \(w_e\) outside this finite set. For the finitely
many codes up through that of \(w_e\), the approximations to \(B_e\)
eventually agree with the limit. The current tree membership of these
strings also agrees eventually with the final tree, since membership
can change only from false to true. At all sufficiently late visits
the search thus chooses \(w_e\), including when it is absent from \(T\).

It follows that the final value of \(u\) at this substage is
\(w_e\) if \(w_e\in T\), and \(v_e\) otherwise. The outgoing node
therefore stabilizes to a fixed child \(v_{e+1}\). Once the choices
at substages through \(e\) have stabilized, they add no more nodes
after the fixed children have been introduced. All additions at later
substages extend \(v_{e+1}\). Only finitely many nodes were introduced
before stabilization, proving the next induction claim.

The nodes \(v_e\) now form a strictly increasing chain of prefixes.
Their union is a path, and any path must pass through every \(v_e\)
since only finitely many nodes lie outside its cone. For each \(e\)
either \(w_e\in B_e\setminus T\), or \(w_e\) is a prefix of
\(v_{e+1}\) and hence of all but finitely many nodes of \(T\).
The first case prevents \(B_e\) from being a subset of \(T\). In the
second case, if \(B_e\subseteq T\), infinitely many other members of
\(B_e\) extend its member \(w_e\). Thus no set on the list is an
infinite antichain of \(T\), as required.
\end{proof}

\subsection{The abstract algebra of a one-path tree}

Write \(\operatorname{FC}(I)\) for the algebra of finite and cofinite
subsets of an infinite set \(I\). For the tree algebra constructed in
Proposition~\ref{prop:t-represent}, the number of paths controls whether
one must keep track of more than finitely many terminal labels when
describing a set or its complement.

\begin{lemma}\label{lem:t-fc}
If \(T\) has just one path, its algebra in
Proposition~\ref{prop:t-represent} is isomorphic to
\(\operatorname{FC}(\mathbb N)\).
\end{lemma}

\begin{proof}
Let \(I\) be the set of terminal nodes of the final tree. Any node off
the path has only finitely many descendants. Otherwise the repeated
choice of a child with infinitely many descendants would give another
path. In particular each sibling of a path node at positive depth has
a terminal descendant. These sibling cones are pairwise disjoint, so
\(I\) is infinite.

Represent an element given at a finite stage by the subset of \(I\)
extending its chosen leaves. Every terminal node extends a unique leaf
of that finite stage, since a terminal node cannot have been split.
The representation therefore respects Boolean operations and is unchanged
by refinement. Each nonempty cell contains a terminal descendant, even
when the cell is on the path, by taking a later sibling. Consequently
the representation is faithful. At each finite stage exactly one leaf
lies on the path. If the element omits this leaf it represents a finite
subset of \(I\), while if it includes this leaf its complement represents
a finite subset. Finally every singleton from \(I\) is represented at
the stage its node appears. Finite unions and complements give all of
\(\operatorname{FC}(I)\), and a bijection of \(I\) with \(\mathbb N\)
completes the proof.
\end{proof}

For example, splitting the rightmost leaf at every step gives a one-path
tree whose other children immediately become terminal. Their names can
be listed in order of introduction. Theorem~\ref{thm:avoid} permits
exactly the same abstract algebra while preventing even an infinite
\(P\)-computable sequence of disjoint unions of cells. In particular,
the proof of Lemma~\ref{lem:t-fc} cannot in general be made effective
by searching for enough terminal descendants of a given node.

\section{Isomorphic fields of tests}\label{sec:copies}

The quotient forgets finite differences. To compare two families of
tests on actual objects, we must recover those differences in a way
consistent with \emph{all} the Boolean operations. We first prove the
relevant classical lifting statement. We then track precisely what
information its construction requires and apply it to the two
presentations of the finite-cofinite algebra.

\subsection{Lifting a specified isomorphism}

A field of subsets of \(U\) is a Boolean subalgebra of
\(\mathcal P(U)\) with complement relative to \(U\). Write
\(\operatorname{Fin}(U)\) for the ideal of finite subsets of \(U\).
A field containing the singletons contains this ideal. For countably
infinite \(U\), its quotient by this ideal can thus be viewed as a
subalgebra of \(\mathcal P(\mathbb N)/\operatorname{Fin}(\mathbb N)\)
after any identification of \(U\) with \(\mathbb N\).

The following is the countable lifting theorem of Geschke
\cite[Theorem~4.1]{t-geschke} in the language of fields of sets.
For the automorphism case see also Bella et al.\ \cite{t-bella}.
Indeed, a permutation inducing a quotient isomorphism carries each
representative to a finite modification of a representative on the
other side, hence into the other field. We give a proof by finite
partitions to obtain the effective version directly.

\begin{theorem}[Lifting]\label{thm:lift}
Let \(\mathcal B,\mathcal C\) be countable fields of subsets of
countably infinite sets \(U,V\), respectively, containing every
singleton of their domains. Given an isomorphism
\[
 \theta:\mathcal B/\operatorname{Fin}(U)
        \longrightarrow\mathcal C/\operatorname{Fin}(V),
\]
there is a bijection \(p:U\to V\) such that
\[
 \{p[B]:B\in\mathcal B\}=\mathcal C,\qquad
                  [p[B]]=\theta([B])\quad(B\in\mathcal B).
\]
\end{theorem}

\begin{proof}
Choose enumerations of both fields. Maintain finite partitions of the
two domains into nonempty cells in their respective fields, with a
one-to-one correspondence between cells. We require each matched pair
\(B,C\) to satisfy one of the following conditions.
\begin{enumerate}
\item Both cells are finite and have the same cardinality.
\item Both cells are infinite and \(\theta([B])=[C]\).
\end{enumerate}
At first the one-cell partitions suffice since the unit maps to the
unit. Refinements will respect existing matches, in the sense that
the children of a given cell are paired with children of its mate.

Take the next listed set \(X\in\mathcal B\) and divide each cell
\(B\) into \(B_0=B\cap X\) and \(B_1=B\setminus X\).
For a finite matched pair, divide \(C\) into parts of cardinalities
\(|B_0|\) and \(|B_1|\). These are members of \(\mathcal C\)
by the singleton assumption. For an infinite pair with one part
\(B_i\) finite, take any subset \(C_i\) of \(C\) of the same finite
size, and use \(C\setminus C_i\) for the other part. Removing a finite
set preserves the original quotient class on each side.

Suppose now that both \(B_0\) and \(B_1\) are infinite. Choose a
representative \(Y\in\mathcal C\) of \(\theta([B_0])\) and take
\[
                   C_0=C\cap Y,\qquad C_1=C\setminus Y.
\]
Because \([B_0]\leq[B]\), the first class is
\([C]\wedge\theta([B_0])=\theta([B_0])\). The other is its
complement relative to \([C]\), hence equals \(\theta([B_1])\).
Both classes are nonzero. These choices keep the cells literally
inside \(C\), even if the representative \(Y\) had finitely many
points outside it. In all cases discard corresponding empty parts.

On the next step use the next set in the enumeration of \(\mathcal C\)
to refine on the right and use \(\theta^{-1}\) to match on the left.
Alternation ensures that each member of either field is eventually
a union of cells. The correspondence at such a stage sends a union
to the union of the matched cells. All subsequent refinements give
the same image. Any finite collection of sets is represented together
at some stage, where unions, intersections and complements are
preserved by the cell matching. We obtain an isomorphism of the
fields, surjective by the steps from the right, inducing \(\theta\)
by the matching conditions.

In particular \(\{u\}\) eventually forms a cell. Its mate is a
singleton \(\{p(u)\}\), which can never be subdivided further.
Every singleton on the right is eventually matched too. This defines
a bijection of the domains. Given a set \(B\) and a point \(u\),
pass to a stage representing \(B\) and \(\{u\}\) together. The image
of \(B\) contains \(p(u)\) exactly when \(u\in B\), which identifies
the constructed field isomorphism with direct image under \(p\).
\end{proof}

\subsection{Effectivity on names of tests}

For a field presented by tests, an oracle computes an isomorphism
on names if it can take a code on the left to a code for its image
on the right. The output can depend on the input code, but all names
of the same test must yield names of the same image. Under finite
extraction equality of tests is decidable by checking emptiness of the
symmetric difference. Thus a forward translation of an isomorphism
also allows the inverse translation by searching for a preimage.
For quotient names the corresponding equality test uses only the
decision of finiteness.

\begin{corollary}\label{cor:t-effective}
Suppose both fields in Theorem~\ref{thm:lift} are presented as in
Definition~\ref{def:b-tests} and admit finite extraction. For each
oracle \(X\), the following are equivalent.
\begin{enumerate}
\item \(X\) computes an isomorphism on names of quotient elements.
\item \(X\) computes an isomorphism on names of tests in the full fields.
\end{enumerate}
A specified isomorphism in the first assertion lifts using that same
oracle. The lift also provides an \(X\)-computable bijection of the
underlying objects.
\end{corollary}

\begin{proof}
In the partition proof represent each cell by a test code. Finiteness
and finite extraction give all required sizes of finite pieces, including
zero. To take a given finite number of points from an infinite cell,
scan the computable domain with the membership test until that many
have been found, then use the singleton and union operations. For the
case of two infinite pieces a quotient output code already names a
representative. The next refinement is therefore effective in \(X\).
To translate an input, run until the step at which its code is processed
and output the union of its corresponding cells. On singleton inputs
extract the unique output point.

Conversely, the atoms of a field containing all singletons are exactly
the singletons. An isomorphism sends atoms to atoms, hence finite unions
of atoms to finite unions of atoms in both directions. It preserves
the relation of finite symmetric difference. Using the image test
code as a quotient name gives the required translation.
\end{proof}

For computable translations this also gives a direct invariance
principle. If \(S\subseteq U\) is computable, the image \(p[S]\)
is computable by the inverse point map. A test meets \(S\) exactly
when its image meets \(p[S]\), so the two hit problems reduce to each
other by the translations on test names. A bare abstract isomorphism
does not supply those translations. Even a computational bound on a
map of points would need a separate argument to bound the cost of
finding names for images of tests.

\subsection{One isomorphism type with different spectra}

Let \(A_0\) be the ordinary computable presentation of
\(\operatorname{FC}(\mathbb N)\). An element has a finite list without
repetitions in increasing order and a bit specifying the listed set
or its complement. Let \(A_1\) be the computable algebra obtained by
applying Proposition~\ref{prop:t-represent} to the tree of
Theorem~\ref{thm:avoid} for a fixed low oracle \(P\).
By Lemma~\ref{lem:t-fc}, \(A_0\) and \(A_1\) are isomorphic.

\begin{theorem}\label{thm:t-separate}
Suppose two fields of tests on computably presented countably infinite
domains satisfy Definition~\ref{def:b-tests} and admit finite extraction.
Suppose their quotients have computable isomorphisms on names with
\(A_0\) and \(A_1\), respectively. Then the two fields are isomorphic
by a bijection of objects. The following conclusions hold for hit
problems on computable selections.
\begin{enumerate}
\item Every c.e.\ degree occurs in the first field.
\item The second field realizes the halting degree but no nonzero
degree below or equal to \(\deg_T P\).
\end{enumerate}
In both fields the hit problem on the whole domain is computable.
\end{theorem}

\begin{proof}
An abstract isomorphism of the quotients lifts by
Theorem~\ref{thm:lift}. The computable identifications in the hypotheses
allow sequences in the respective quotients to be treated as sequences
in \(A_0\) and \(A_1\). Finite extraction makes every \(F_S\)
computable. Thus by Theorem~\ref{thm:criterion} a nonzero c.e.\ degree
occurs exactly when it computes a member of the corresponding
\(\mathcal D(A_i)\). The empty selection realizes zero.

In \(A_0\) the singleton lists provide a computable sequence.
In \(A_1\) any such sequence computed by \(P\) would give a
\(P\)-computable infinite antichain by Proposition~\ref{prop:t-represent}.
This also excludes sequences computable by any weaker oracle.
On the other hand, a nonzero element fails to be an atom precisely
when a search for a strictly smaller nonzero element succeeds.
The halting oracle therefore decides the atom predicate and can list
distinct atoms of \(A_1\) indefinitely. These atoms supply the sequence
for the halting degree. Finally, a test on the entire domain hits if it
is infinite or if its extracted finite list is nonempty.
\end{proof}

One can realize the hypotheses at the level of test fields without a
coding by graphs. For any computable nontrivial Boolean algebra \(A\)
enumerated as \((a_i)\), take as objects all pairs \((n,b)\) with
\(b\) an atom of the finite subalgebra generated by the first \(n\)
elements. To present these pairs effectively, form all meets of choices
of a generator or its complement, discard zero results and identify
duplicate labels. For \(n=0\) use the single label \(1\).
Each level is finite and nonempty. For a generator \(a_i\), the
corresponding test accepts \((n,b)\) exactly when \(i<n\) and
\(b\leq a_i\). Include singleton tests and take all Boolean expressions
in these tests.

Above every level and object explicitly mentioned in an expression,
evaluate its singleton tests as false and its generator tests as the
corresponding elements of \(A\). The result is some \(a\in A\).
On each sufficiently late level the expression then selects exactly
the cells below \(a\), by induction on its Boolean operations.
A nonzero \(a\) selects at least one cell on every such level.
If \(a=0\) the entire trace can be obtained from the finitely many
earlier levels. The bound is computable from the expression, so this
gives finite extraction and a computable isomorphism from the quotient
to \(A\), with an inverse obtained by looking up generators. This direct
construction explains the role of repeated finite partitions. The
application to cycle lengths will require periodic tests and a space
bound on membership as well.

The complexity of translating the two presentations can be measured
more precisely. Let \(J\) be the set of names of atoms of \(A_1\).
An oracle computing an isomorphism \(A_0\to A_1\) computes \(J\) by
translating back to \(A_0\) and recognizing singleton lists. Conversely
\(J\) gives an enumeration of the atoms of \(A_1\) without repetitions.
Send each singleton of \(A_0\) to the corresponding atom in that
enumeration, extending to finite unions and their complements. This
computes an isomorphism because every element of \(A_1\) has one of
these two forms, and two distinct finite lists of atoms have distinct
joins. A finite join cannot be the complement of another finite join,
since some atom lies outside their union.

It follows from Corollary~\ref{cor:t-effective} that \(\deg_T J\)
is the least degree computing an isomorphism on names of the two full
fields in Theorem~\ref{thm:t-separate}. In particular \(J\leq_T
\varnothing'\) and \(J\not\leq_T P\). The latter assertion follows
because listing the atoms already produces a disjoint sequence.
This minimum concerns translations of test codes. The proof does not
recover such a translation from an arbitrary bijection of points given
only by its values on individual objects.

Finally take a noncomputable low c.e.\ set \(P\) as supplied by
Lemma~\ref{lem:b-avoid}. Its own degree occurs in the first field
and is absent in the second. More generally, when a low oracle is fixed
in advance, the same construction simultaneously excludes every
nonzero c.e.\ degree it computes. The distinction concerns how tests
are presented even when the fields, their singleton atoms, and their
quotients by finite sets can all be matched by one bijection.

\section{Realization by cycle lengths}\label{sec:realize}

We begin with a computable Boolean algebra and end with a class of
graphs. In the arithmetic step every periodic test on a constructed
domain must have a meaning in the original algebra. In the logical
step every sentence must reduce to a periodic test together with a
decidable question about forests. Each reverse translation is needed
for the lower bound.

\subsection{Finite records of Boolean choices}

Let $A$ be nontrivial. Fix a computable enumeration $a_0,a_1,\ldots$
of its elements with repetitions allowed. Given an element, search for
an index by decidable equality. For $k\geq0$ and a bit string
$b=(b_0,\ldots,b_{k-1})$ write
\[
       a[b]=\bigwedge_{i<k} a_i^{b_i},
       \qquad a_i^1=a_i,\quad a_i^0=\neg a_i.
\]
The empty meet is 1. The table $V_k$ consists of the strings with
$a[b]\ne 0$. Its columns may contain repetitions or complements of
earlier columns. For example, if $a_2=a_0\vee a_1$, the first three
bits satisfy $b_2=b_0\vee b_1$.

\begin{lemma}\label{lem:project}
For $k\geq r$, projection onto the first $r$ positions sends $V_k$
onto $V_r$. For each $b\in V_r$, the join of $a[c]$ over its extensions
in $V_k$ equals $a[b]$.
\end{lemma}
\begin{proof}
For one extra position split $a[b]$ by $a_r$ and its complement.
The two pieces have zero meet and join $a[b]$. Discarding zero
pieces preserves the join. Both pieces vanish if the original
element vanishes. Iterate $k-r$ times.
\end{proof}

A fixed machine prints complete tables in order of increasing $k$,
with marked ends. It tries every bit string and uses the given Boolean
operations and equality. The initial table $V_0$ is available for free.
Require at least $k$ transitions before completing $V_k$, for example
by printing its index in unary. Let $k(n)$ be the last index completed
after $n$ transitions. It is nondecreasing, unbounded and at most $n$.
We need no bound on the time before any chosen table is complete.

For $n\geq3$ put
\[
 M_n=\prod_{\substack{1\leq j\leq n\\j\text{ odd}}}j,\qquad
 I_n=\{M_n(2^n+c):0\leq c<2^n\}.
\]
These finite sets lie in disjoint intervals, since their maxima
are strictly below $M_n2^{n+1}\leq M_{n+1}2^{n+1}$.
Read binary digits from the least significant end. For $t\in I_n$
let $b(t,n)$ be the string of the low $n$ digits of $t$. Define
\begin{equation}\label{eq:band}
 U\cap I_n=
 \{t\in I_n:b(t,n)=v0^{\,n-k(n)}
                    \text{ for some }v\in V_{k(n)}\},
 \qquad U\subseteq\bigcup_{n\geq3}I_n .
\end{equation}
The digits used are those of the length $t$ itself.
The map $c\mapsto M_nc\bmod 2^n$ permutes the $2^n$ residues:
if two products agree modulo $2^n$, cancel the odd factor one power
of two at a time. Thus each row of the latest table gives exactly
one selected length in $I_n$. In particular $U$ is infinite.

\begin{example}
Suppose that the last table records two complementary elements
$a_0,a_1=\neg a_0$, both nonzero. The surviving residues modulo $2^n$
are 1 and 2. For a small illustration take $n=3$ and impose these
two residues by hand. Here $M_3=3$ and
\[
 \begin{array}{c|rrrrrrrr}
 c &0&1&2&3&4&5&6&7\\ \hline
 t &24&27&30&33&36&39&42&45\\
 t\bmod8&0&3&6&1&4&7&2&5
 \end{array}
\]
so the selected lengths would be 33 and 42. Both are divisible by
3, but parity distinguishes their first bits. This illustrates the
congruences independently of the actual running time for the table.
\end{example}

\begin{lemma}\label{lem:unary}
Membership of $1^t$ with $t\in U$ is decidable in deterministic
logarithmic space.
\end{lemma}
\begin{proof}
Count $t$ and search $3\leq n\leq\lfloor\log_2 t\rfloor$ for the
band. Reject the empty input separately. Form powers of two and
successive odd products, capping every result above $t$ at $t+1$.
A lower endpoint above $t$ ends the search. In a candidate interval
use division with remainder to check the exact multiple condition.
These operations use repeated addition or subtraction with a constant
number of binary counters.

For the unique possible $n$ simulate the fixed machine through
$n$ transitions. Only $O(n)$ work cells and output symbols can
have been used. The last complete table, the low digits of $t$
and the simulation all fit within $O(\log(t+2))$ space.
Check \eqref{eq:band} directly. The algorithm never continues the
simulation to finish a partially printed table.
\end{proof}

\begin{proposition}\label{prop:arithmetic}
The quotient $\mathcal T(U)/\mathrm{Fin}$ admits an isomorphism
onto $A$ effective on codes in both directions. Finite members of
$\mathcal T(U)$ can be recognized and completely listed.
\end{proposition}
\begin{proof}
Specify a periodic test by a threshold $h$, an explicit finite
initial part and an accepting set of residues modulo
$p=2^r d$, where $d$ is odd. Compute $n_0\geq3$ large enough that
\[
      n_0\geq r,\quad n_0\geq d,\quad
      2^{n_0}\geq h,\quad k(n_0)\geq r.
\]
This search halts even with no time bound on the original algebra.
For $n\geq n_0$, every $t\in I_n$ is divisible by $d$, since $d$
itself occurs in the product $M_n$. Therefore the residue modulo $p$
is determined by the low $r$ bits. Indeed the multiples
$jd$ for $0\leq j<2^r$ give all residues modulo $2^r$ exactly
once. This also covers $r=0$ or $d=1$.

Let $J$ be the subset of $V_r$ whose low bits correspond to accepted
residues by this conversion. Associate to the test the element
\[
                         \bigvee_{b\in J}a[b].
\]
The nonzero $a[b]$ for $b\in V_r$ are disjoint and join to 1 by
Lemma~\ref{lem:project}. To compare several tests, pass to the
largest bit length and a common threshold. Refining their partitions
by the same lemma shows that the association respects Boolean operations.
If the assigned element is nonzero, an accepted row extends to
a selected length in every band beyond the cutoff. If it is zero,
there are no accepted rows beyond the cutoff and all earlier bands
can be generated and searched. Thus the kernel is exactly the finite
sets. In particular two codes giving the same trace have the same
image, and equality of images implies finite symmetric difference.

For the inverse on quotient codes take $a_i$ to the test that bit
$i$ is 1. This test has period $2^{i+1}$. Its image is $a_i$ by
the partition argument, proving surjectivity and giving the required
translation. No choice of an atom of $A$ has entered the algorithm.
\end{proof}

\subsection{Logical and order preliminaries}

We record the finite versions of the two general tools used below.
The first is the word correspondence of B\"uchi, Elgot and
Trakhtenbrot, for which we give the construction following
\cite{g-thomas}. A deterministic finite automaton has a finite set of
states, a start state, an accepting subset and a transition from each
state for each input letter. A word is accepted when the state reached
after its last letter is accepting. A nondeterministic automaton
allows several choices and accepts if some run accepts. A deterministic
state can record the set of possible states of a nondeterministic
machine, starting with its initial set and updating by taking the
union of possible next states. This makes the two definitions of a
regular language equivalent.

\begin{lemma}[Finite words]\label{lem:words}
On finite words with the position order and a unary predicate for
each letter, monadic second-order sentences and finite automata can
be translated effectively into one another. Emptiness is decidable.
Over a one-letter alphabet the possible sets of accepted lengths
are exactly the ultimately periodic sets, with effective translations.
\end{lemma}
\begin{proof}
First-order variables range over positions. Monadic second-order
variables range over subsets of positions. Encode free variables by
adding a bit track per variable to the letters. For each individual
track insist on exactly one marked position, which a finite state
can check by counting up to two. Set tracks are unrestricted.
Atomic tests for equality, order, letter and membership need only
remember the relative arrivals of individual marks and the data
at those marks. Equality of set tracks is a letterwise comparison.
Hence each atomic formula accepts a regular set of legal encodings.

Conjunction uses product states. Negation complements the accepting
states of a total deterministic machine and intersects with the
legality check. Existential quantification guesses one deleted
track nondeterministically, using a machine that already checks
legality. These operations cover all formulas, including their
behavior on the empty order.

Conversely, for a nonempty word use a set variable for each state
to describe the positions where the machine is in that state just
after reading the letter. Require these sets to partition the positions.
At the least position enforce the transition from the start state.
On each consecutive pair enforce the transition using the letter
of the second position. Require the last position to have an accepting
state. All these conditions are expressible because consecutiveness
means strict order with no intermediate position. Add the empty-word
case if the start state accepts. This gives a sentence.

A search through reachable states decides emptiness. On one letter
the run enters a cycle within the number of states, by repetition.
Conversely a counter up to the threshold followed by a cyclic counter
of the period suffices for any ultimately periodic predicate.
\end{proof}

A quasi-order is reflexive and transitive. Write $x\leq y$ for its
relation. In a wqo every infinite sequence has an infinite nondecreasing
subsequence. Here is a brief proof of the Ramsey argument we use.
Color each pair of indices $i<j$ by whether $x_i\leq x_j$. Choose
the least index, keep an infinite set of later indices of a single
color from it, and repeat inside the retained set. Each chosen index
has one color to all subsequent chosen indices. Restricting to an
infinite subsequence with the same such color gives a homogeneous
set. Its color must be positive by the wqo property. The argument
works for any finite coloring up to the last sentence. It also
proves that finite products of wqo's are wqo by successive thinning.
A finite union of wqo subsets is wqo by the infinite pigeonhole
principle. The natural numbers with their usual order are wqo, since
a sequence with no increasing pair would be strictly decreasing.

We use the minimal bad sequence method of Nash-Williams~\cite{g-nash}.
\begin{lemma}[Higman {\cite{g-higman}}]\label{lem:higman}
If the letters form a wqo, then finite lists of letters are wqo under
embedding as a subsequence with each matched letter allowed to increase.
\end{lemma}
\begin{proof}
Call a sequence bad if no earlier list embeds in a later one.
If an infinite bad sequence exists, choose $w_i$ recursively of least
length among the possible next terms of a prefix admitting an infinite
bad continuation. Each finite prefix of the resulting sequence is
bad, so the sequence is bad. No $w_i$ is empty. Write $w_i=v_i a_i$
with $a_i$ its last letter. Choose $i_0<i_1<\cdots$ with the
$a_{i_j}$ nondecreasing. The sequence
\[
 w_0,\ldots,w_{i_0-1},v_{i_0},v_{i_1},\ldots
\]
is bad. An embedding from the old prefix into a shortened list
would work also into the original list. An embedding between
shortened lists extends by their last letters. Either contradicts
badness of the original sequence. But $v_{i_0}$ is shorter than
$w_{i_0}$, contradicting the choice at that step.
\end{proof}

In a wqo every upward closed set is generated by a finite subset.
Otherwise one can choose an element of the set and repeatedly choose
a new element outside the upward closure of all earlier choices.
This gives a bad sequence. Consequently every downset in a wqo is
specified by finitely many exclusions relative to the ambient order.
We use this argument for existence. It gives no algorithm to recover
the exclusions from a program recognizing the downset.

\subsection{From graphs to lengths and back}

We take explicit finite graphs, for instance adjacency matrices with
vertices numbered from 1 to the number of vertices. In the two-sorted
incidence language the domains are vertices and edges, with incidence
between them and equality in each sort. Second-order variables range
over all subsets of their indicated sort. Adjacency means the existence
of an edge incident with the two distinct vertices. In $\mathrm{MSO}_1$
we work directly with adjacency and quantify only vertices and vertex
sets. All interpretations below preserve the truth of sentences:
replace atomic formulas by their defining tests, guard individual
quantifiers by the appropriate domains and set quantifiers by the
condition that every member belongs to the domain. Induction on formulas
verifies this rule, since guarded assignments range over precisely
the objects of the interpreted sort.

\begin{lemma}\label{lem:walk}
On explicit graphs with maximum degree at most three and at most two
vertices of degree three, component membership, component sizes and
edge counts can be computed in deterministic logarithmic space.
The degree promises can also be tested within that bound.
\end{lemma}
\begin{proof}
Scan all neighborhoods and store the at most two exceptional vertices
$J$, rejecting a failed promise. In the graph with $J$ deleted,
each component is a path or cycle. From a start vertex try each
possible first step, always taking the unique next edge different
from the one just used. Stop at an endpoint or after the number of
vertices in steps. Remembering the previous vertex, current vertex
and a counter suffices. These walks visit every vertex in the start
component and also handle a cycle. Check the start itself separately.

For two specified vertices $x,y$ consider the set $J\cup\{x,y\}$ of
size at most four. Join two distinct members in an auxiliary graph
when they are adjacent in the original, or each has a neighbor outside
$J$ with the two neighbors connected in the graph with $J$ deleted.
The tests use the preceding walks and repeated scans. Such a join
gives a walk in the original graph. Conversely splitting a path from
$x$ to $y$ at visits to $J$ gives these joins. Thus connectivity is
decided by the auxiliary graph. To count vertices or edges in a
component, rescan the graph and test connectivity to a representative.
Use the least numbered member for a unique representative when
listing components. All loops have fixed nesting depth and all
counters are polynomially bounded.
\end{proof}

\begin{lemma}\label{lem:forest}
Every downset of linear forests has decidable $\mathrm{MSO}_2$
satisfiability.
\end{lemma}
\begin{proof}
List the sizes of the path components in any order. A Higman embedding
of two such lists gives an embedding as a subgraph, by using initial
segments of distinct paths. Lemma~\ref{lem:higman} and the finite
basis argument therefore give a fixed finite list of forbidden
subgraphs within the linear forests. A fixed subgraph occurs if one
can name distinct vertices realizing all its edges. Additional edges
are allowed, so these are first-order tests.

Code each path by a nonempty block of one repeated letter and end
each block with a separator. The empty code represents the empty
graph. Valid codes form a regular language. Nonseparator positions
are vertices, and a position followed immediately by another
nonseparator names the edge between them. This defines all incidence
tests in the word. Translate the sentence conjoined with the finite
exclusions, intersect with the valid codes and decide emptiness by
Lemma~\ref{lem:words}.
\end{proof}

\begin{lemma}\label{lem:cyctrace}
On single cycles the traces of $\mathrm{MSO}_1$ and
$\mathrm{MSO}_2$ sentences are exactly the ultimately periodic
tests on lengths at least three. Both translations are effective.
An $\mathrm{MSO}_1$ sentence realizing a test can be made false
on every graph other than a single cycle.
\end{lemma}
\begin{proof}
Represent a cycle by a linear order of length at least three, with
the last position followed cyclically by the first. Positions name
vertices, and in the other sort each position names the edge from
it to its cyclic successor. Incidence is first-order definable in
the order. Lemma~\ref{lem:words} supplies the upper translation.

For the reverse direction require at least three vertices, degree
two everywhere and connectivity. Connectivity is expressed by
requiring an edge across every nonempty proper vertex cut. A finite
connected graph with this degree condition is a cycle, since following
unused edges until returning forms a cycle whose vertices have no
remaining incident edges. Choose adjacent vertices $u,v$ and omit
that adjacency in both directions. The remaining graph is a path
from $u$ to $v$. To define the order from $u$, declare $x\leq y$
if $x=u$, $x=y$, or $x$ is distinct from $u,y$ and its deletion
separates $u$ from $y$ in the path. Separation again has a vertex-cut
definition. The word sentence for the desired test now applies in
this order. Every allowed choice of ends yields an order of the
same length. All operations have used only vertex variables and
sets of vertices.
\end{proof}

\subsection{The spectrum on the graph classes}

For each computable downset $K\subseteq\mathcal G(U)$ put
$S_K=\{t:C_t\in K\}$. Its unary membership is computable by building
a cycle of the given length. The same implication holds in logarithmic
space: on demand one can generate the requested bit of the cycle's
adjacency matrix by comparing indices and checking the two extreme
positions. The entire matrix need never be stored. In the opposite
direction, given $S\subseteq U$, the class consisting of the linear
forests and the individual cycles of lengths in $S$ is a downset
because every proper subgraph of a cycle is a linear forest.
Membership reduces to checking the shapes and, on a single cycle,
running the length test. Lemma~\ref{lem:walk} and a counter simulating
a unary input head show that this also preserves logarithmic space.

\begin{proof}[Proof of Theorem~\ref{main:cycles}]
Take the lengths in \eqref{eq:band}. Proposition~\ref{prop:arithmetic}
applies to the computable Boolean operations on periodic tests, which
are implemented by common thresholds and common multiples of periods.
Singletons are available by exact length tests. For a fixed computable
downset $K$ and either logic $L$, we have
\begin{equation}\label{eq:cycledegree}
                \mathrm{SAT}_L(K)\equiv_T H_{S_K},
\end{equation}
where the right side uses periodic tests restricted to $U$.
For the forward reduction test the forest part by
Lemma~\ref{lem:forest}. If it gives no model, use the periodic trace
of the query from Lemma~\ref{lem:cyctrace}. For the reverse reduction,
ask the sentence that implements the periodic test and excludes the
forest part. The upper reduction may depend on a finite basis for
the forest part of $K$. The lower reduction is uniform.

All computable selections can be lifted to graph classes, and
Theorem~\ref{thm:clock} shows that already the unary logspace selections
attain the entire spectrum from Theorem~\ref{thm:criterion}.
The translations of quotient codes preserve the oracles capable of
producing disjoint sequences. This gives exactly the degrees in the
statement for both membership bounds. For the ambient class itself,
the selection $U$ meets every infinite trace, and on finite traces one
can check whether the list is empty.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:graph}]
Apply the construction of Theorem~\ref{main:cycles} twice, using
the two presentations of the finite--cofinite algebra from
Section~\ref{sec:copies}. Theorem~\ref{thm:t-separate} yields all
the degree assertions. It applies because each field of cycle tests
contains the singletons, has effective finite extraction and realizes
the required quotient with effective translations. Lemma~\ref{lem:unary}
and the graph membership procedure give the space bound.

By Theorem~\ref{thm:lift} the abstract quotient isomorphism lifts to
a bijection of the cycle lengths carrying the entire field of tests
onto the other field. Extend this bijection to graphs by fixing the
linear forests. To check its effect on sentences, let $\gamma$ say
that the graph is a single cycle. For an input sentence $\varphi$
let $\psi$ be an $\mathrm{MSO}_1$ sentence for the image of its
cycle part under the bijection. The sentence
\[
              (\neg\gamma\wedge\varphi)\ \vee\ (\gamma\wedge\psi)
\]
defines its image in the other class. The inverse bijection has the
same property. The same choice of bijection works for both logics
because their cycle traces coincide. This proves all assertions.
\end{proof}

\begin{corollary}\label{cor:treegraph}
Let $T$ be any infinite c.e.\ completely branching binary tree.
There is a unary logspace set $U$ for which the monadic spectrum of
$\mathcal G(U)$ on logspace subgraph ideals is
\[
 \{\mathbf 0\}\cup
 \{\mathbf d\in\mathcal E:\mathbf d\text{ computes an infinite antichain of }T\}.
\]
Conversely, among the classes produced by Theorem~\ref{main:cycles}
from infinite algebras, all spectra have this form.
\end{corollary}
\begin{proof}
Use each direction of Proposition~\ref{prop:t-represent} and the
degree equality of Theorem~\ref{main:cycles}. The occurrence of zero
is independent of the tree problem since an empty selection always
has computable hits.
\end{proof}

There are two different trees in the discussion of graphs. The tree
in Corollary~\ref{cor:treegraph} records successive splittings of
Boolean elements. There is no requirement that the graphs in
$\mathcal G(U)$ contain it. In fact those graphs have maximum degree
two. This distinction makes it possible for the representation to
retain the difficulty of the choice problem while using only cycles
to present its tests.

\subsection{A transfer principle for periodic tests}

We next isolate the arithmetic reduction used in the structural
applications. It gives more control of the witnesses than asking
only for a Turing degree. In particular the same selection will work
for several logical languages of different expressive power.

\begin{theorem}[Periodic transfer]\label{thm:periodic}
Let $X$ be a class of explicitly encoded objects with a quasi-order.
Suppose $B$ is a downward closed subclass and $(a_t)_{t\geq0}$ a
sequence of pairwise incomparable objects outside $B$ with every
strict predecessor in $B$. Work up to equivalence, so that including
$a_t$ includes its equivalence class. Require logspace recognition of
$B$ and of the union of the displayed classes, and logspace recovery
of $t$ there. Require $t$ to be at most polynomial in the input size.

Assume a family of decidable tests for which hits on $B$ are decidable
and the trace of each query on $(a_t)$ is effectively ultimately
periodic. Assume also that one can ask every single congruence on $t$
by a test missing $B$. Then every c.e.\ set $W$ has a corresponding
logspace downset $K$ with
\[
                    W\leq_m H(K)\leq_{\mathrm{tt}} W.
\]
Here $\leq_m$ uses one computably produced query whose answer equals
the input answer. The truth-table upper reduction uses only a finite
disjunction of nonadaptive queries and computable constants.
The lower and upper hypotheses may use different languages, with
the corresponding reductions for each. On the same downset, tests
with decidable background hits and effectively eventually constant
traces have decidable hits.
\end{theorem}

\begin{proof}
Fix a machine listing $W$. Declare the even rows $n\geq2$ active
permanently. Declare the row $2x+3$ active from the first step at
which the enumerator prints $x$. Put
\[
 S=\{s!+n!:2\leq n<s,\ n\text{ active by step }s\},\qquad
 K=B\cup\{a_t:t\in S\}.
\]
Downward closure follows directly from the predecessor condition.
For an index of the proposed form, $s!<t<(s+1)!$ determines $s$.
Subtract $s!$ and test whether the result is a factorial of the
permitted smaller index. Computing factorials capped at $t+1$ and
testing the row require logarithmic space, since $s!\geq 2^{s-1}$.
A fixed machine in $s$ steps visits only $O(s)$ cells. It can be
simulated with its output for this many steps within the same space
bound. The hypothesis on the size of $t$ ensures that this is still
logarithmic in the original input.

For each $r\geq2$, among indices of the prescribed form,
\[
              s!+n!\equiv r!\pmod{(r+1)!}
              \quad\Longleftrightarrow\quad n=r .
\]
If $s<r$, the sum is strictly below $r!$. If $s=r$, it lies strictly
between $r!$ and $(r+1)!$. For $s>r$ the larger factorial is zero
modulo $(r+1)!$. The remaining factorial has residue $r!$ only for
$n=r$, since for $n>r$ it too vanishes. The congruence with $r=2x+3$
therefore has a witness if and only if $x\in W$. The ability to
exclude $B$ in this query is essential.

For the other reduction first test the background. If necessary compute
a threshold $h$ and period $p$ on the sequence, and take
$m=\max(3,h,p)$. For $s<m$ test all permitted pairs by simulation.
When $s\geq m$ and $n<m$, the trace is evaluated in its periodic tail
at residue $n!\bmod p$. Every accepting even row contributes a
positive constant. An accepting odd row contributes the question
whether $(n-3)/2\in W$, because entry at any stage can be witnessed
by all sufficiently large $s$. For $n\geq m$ the residue is zero and
an even row always realizes this case. All the queries have thus been
specified before any oracle answer is used.

Finally the selected indices are unbounded. For an eventually constant
trace, an accepting tail therefore supplies a witness. Otherwise one
checks the finitely many earlier indices by membership in $S$ and
also checks the background.
\end{proof}

\subsection{An exact calculation when finite tests carry information}
\label{sec:splits}

Theorem~\ref{main:cycles} realizes a prescribed quotient with effective
finite extraction. We now keep a very small quotient and let the
finite tests carry all the information instead. This gives graph
examples for the other term of Theorem~\ref{thm:criterion} and
illustrates which hypotheses of Theorem~\ref{main:graph} are doing
work.

A \emph{split} of a c.e. set $D$ is a set $E\subseteq D$ such that
$E$ and $D\setminus E$ are both c.e. One may think of the two sets
as two output lists. The information that an integer is in $D$ allows
one to wait for that integer on one of the lists, so $E\leq_T D$.
There need be no prescribed time by which a particular member of $D$
has appeared on one of them.

\begin{theorem}[Degrees of splits]\label{thm:splits}
For every infinite c.e. set $D$ there exists a unary logspace set of
lengths $U_D$ with the following properties.
\begin{enumerate}
\item On $U_D$ every ultimately periodic test is finite or cofinite,
and the alternative is decidable from the test code.
\item The degree of extracting the complete lists for the finite
tests is $\deg_T D$. The same degree is the maximum satisfiability
degree on logspace subgraph ideals of $\mathcal G(U_D)$, attained
by the ambient class itself.
\item For either monadic logic, on computable subgraph ideals,
\[
 \operatorname{Spec}_{L,\mathrm{comp}}(\mathcal G(U_D))
       =\{\deg_T E:E\text{ is a split of }D\}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Fix an enumerator of $D$. For $x\in D$ let $e_x$ be its first
appearance step. Put
\[
 r_x=x+2,\qquad s_x=\max\{e_x,r_x+1\},\qquad
 t_x=s_x!+r_x!,\qquad U_D=\{t_x:x\in D\}.
\]
For a candidate length use the decoding in Theorem~\ref{thm:periodic}.
Having found $s,r$, simulate the enumerator for $s$ steps. Require
that $x=r-2$ has appeared and the maximum of its first appearance
step and $r+1$ equals $s$. This verifies membership in logarithmic
space. Each $x\in D$ contributes exactly one length and the test
\begin{equation}\label{eq:rowtest}
                     t\equiv r_x!\pmod{(r_x+1)!}
\end{equation}
restricted to $U_D$ has either that sole witness or none.

Given threshold $h$ and period $p$, for every $x\geq m=\max(h,p,3)$
both factorials are divisible by $p$ and the length exceeds $h$.
The residue zero therefore decides the finite versus cofinite
alternative, since $D$ is infinite. In the finite case ask $D$ for
the members below $m$, simulate to find their first appearances,
and check the lengths so obtained. Conversely, extraction applied
to \eqref{eq:rowtest} decides $D$. Here extraction is considered as
a function returning a sorted list on a finite test and a separate
symbol on an infinite one. The infinitude test is computable, so the
same degree results if only promised finite inputs are used.

Let $S\subseteq U_D$ be computable. Define
\[
                         E_S=\{x\in D:t_x\in S\}.
\]
This is a split, since when $x$ enters $D$ one knows $t_x$ and
can run the decision procedure for $S$. The single congruence
\eqref{eq:rowtest} reduces membership in $E_S$ to hits on $S$.
If $S$ is finite both problems are computable. If $S$ is infinite,
every cofinite test meets it. For a finite test ask $E_S$ about
$x<m$ and recover $t_x$ for each positive answer by simulating the
fixed enumeration. This decides all hits.

In the opposite direction, suppose $E$ is a split. Reject proposed
lengths outside $U_D$. On an accepted length recover $x$ and wait
until $x$ appears in one of the two enumerations for the split.
This halts because the length certifies $x\in D$. Accept just when
the appearance is on the $E$ side. Thus a computable selection
realizes the degree of $E$. Finally apply \eqref{eq:cycledegree},
which only used computability of the selection and the forest
argument. The full choice of lengths is itself logspace and corresponds
to the split $D$, giving the maximum also for the smaller resource
bound.
\end{proof}

\begin{remark}
The waiting step in the last paragraph does not give logarithmic
space. For the logspace spectrum there is an exact formulation that
retains the cost of the split. It consists of the degrees of the sets
\[
                \{x\in D:1^{t_x}\in R\}
\]
as $R$ ranges over unary logspace languages. Indeed a logspace
subgraph ideal gives such a test on canonical cycles. Conversely,
intersect $R$ with the lengths in $U_D$ and add all linear forests.
This observation keeps the membership bound separate from the
unbounded time allowed in Turing reductions.
\end{remark}

\begin{corollary}\label{cor:maxima}
Every c.e. degree occurs as the maximum monadic spectrum degree on
logspace subgraph ideals of a logspace subgraph ideal of maximum
degree two. There is such an ambient family with a nonzero maximum
strictly below the halting degree.
\end{corollary}
\begin{proof}
To make a representative infinite without changing its degree,
include all even numbers and use the odd numbers for its original
members. Apply Theorem~\ref{thm:splits}. For a strict intermediate
maximum take the low noncomputable c.e. set from
Lemma~\ref{lem:b-avoid}. Its degree is strictly below the halting
degree, since equivalence to the halting set would make its jump
strictly above that of the empty set, contrary to lowness.
\end{proof}

The same arithmetic gives a comparison with
Theorem~\ref{main:graph}. If $D$ is infinite and computable,
$\mathcal G(U_D)$ is not wqo, yet every computable subideal has
decidable monadic satisfiability. If $D$ is noncomputable, the
quotient still has only two elements, but the ambient satisfiability
problem has degree $\deg_T D$. Thus the maximum may come entirely
from single-witness tests. In Theorem~\ref{main:graph}, on the other
hand, the finite tests have effective extraction and the two ambient
problems are decidable.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.8cm,y=.56cm,font=\small]
\foreach \x/\name in {0/{One witness},7.6/{Persistent activation}} {
 \begin{scope}[xshift=\x cm]
 \node[font=\small\bfseries,text=ink] at (3.5,1.4) {\name};
 \foreach \s in {3,...,9}{\node[font=\scriptsize] at (\s-2,.4) {\s};}
 \foreach \r in {2,...,6}{
  \node[font=\scriptsize] at (0,1-\r){\r};
  \foreach \s in {3,...,9}{
   \ifnum\s>\r
    \draw[ink!30] (\s-2,1-\r) circle (2pt);
   \fi
  }
 }
 \node[font=\scriptsize,text=ink] at (3.7,-6) {stage $s$ across, row $r$ down};
 \end{scope}
}
\foreach \r/\t in {2/3,3/6,4/5,6/8}{
 \fill[sea] (\t-2,1-\r) circle (2.4pt);
}
\begin{scope}[xshift=7.6cm]
\foreach \r/\t in {2/3,3/6,4/5,6/7}{
 \foreach \s in {\t,...,9}{
  \fill[sea] (\s-2,1-\r) circle (2.4pt);
 }
}
\end{scope}
\end{tikzpicture}
\caption{Each position represents $s!+r!$ for $s>r$. Solid dots
are selected. On the left each occupied row has one witness. On
the right every even row is present from its first eligible stage,
and row 3 has entered at stage 6. In both constructions a single
congruence can select a row.}\label{fig:rows}
\end{figure}

\subsection{Removing the effectiveness assumption on the ambient class}
\label{sec:ideals}

We have required a membership algorithm for the subideal whose degree
we measure. It is possible to keep that requirement and drop every
algorithmic assumption on the ambient family. The difference can be
seen in the existence of a largest degree. We give an explicit
construction using the same congruences as in Section~\ref{sec:splits}.

For sets $B,C$ put $B\oplus C=\{2x:x\in B\}\cup\{2x+1:x\in C\}$.
Its degree is the least upper bound of the two degrees, since one
can recover either column, and an oracle computing both columns
decides the join by parity. We use the same terminology for a finite
number of columns, encoding an index and an entry by a pair. A
\emph{degree ideal} in $\mathcal E$ is a nonempty subset closed
downward among c.e. degrees and closed under finite joins. This use
of ideal includes a join condition in addition to downward closure.

\begin{theorem}\label{thm:ideals}
For every degree ideal $J$ in $\mathcal E$ there is a set of lengths
$U$ such that
\[
             \operatorname{Spec}_{L,\mathcal R}(\mathcal G(U))=J
\]
for both monadic logics and both membership bounds. Every ultimately
periodic test on $U$ is finite or cofinite. No effectiveness of $U$
is asserted.
\end{theorem}

\begin{proof}
We first construct an infinite set $I$ containing no infinite c.e.
subset. Keep disjoint finite lists of included and excluded numbers.
At step $i$, include a fresh number larger than every number on
either list. If $W_i$ is infinite, exclude one of its members still
on neither list. Only finitely many numbers are unavailable at this
step. The set of included numbers has the desired property, since
each infinite $W_i$ loses a member. This argument uses an infinitude
question and makes no claim to compute the lists. Write $k_i$ for
the number included at step $i$.

Choose a sequence of infinite c.e. sets $B_i$ whose degrees exhaust
$J$, allowing repetitions. This is possible because there are only
countably many programs and one can add an infinite computable
column. Choose a particular enumerator for each $B_i$. The sequence
of these choices need not be computable.

Use the bijection
\[
           \langle k,y\rangle=(k+y)(k+y+1)/2+y
\]
from $\mathbb N^2$ onto $\mathbb N$. For a fixed sum $k+y$ the
values fill a consecutive interval ending immediately before the
interval for the next sum. For $y\in B_i$ let $e(i,y)$ be its first
appearance step in the chosen enumeration and put
\[
 r=2+\langle k_i,y\rangle,\qquad
 s=\max\{r+1,e(i,y)\},\qquad u(i,y)=s!+r!.
\]
Use precisely these lengths as $U$. Each row has at most one
witness. As in Theorem~\ref{thm:splits}, all sufficiently large
rows take residue zero for any fixed period. This proves the last
assertion about tests.

For the lower inclusion fix $i$. A program can contain the constant
$k_i$ and the particular enumerator for $B_i$. On a proposed length
decode the two factorials and invert the pairing on $r-2$. Reject
unless the first coordinate is $k_i$. For second coordinate $y$
simulate the enumerator for $s$ steps and check the formula for $s$,
requiring an appearance. The inverse pairing can be found by a loop
over sums up to $r$, using arithmetic with $O(\log(r+2))$ bits.
The simulation and length decoding have the logarithmic space bound
of Theorem~\ref{thm:periodic}. Adjoin all linear forests to this one
column of cycles. The resulting subideal realizes $\deg_T B_i$ by
the row test and the finite versus cofinite argument of
Theorem~\ref{thm:splits}. In that argument a bound on $r$ also bounds
$y$, so the upper reduction needs only finitely many queries.

Conversely, let $K$ be any computable subideal of $\mathcal G(U)$.
Enumerate its cycle lengths and decode the first coordinates of
their rows. This gives a c.e. subset of $I$, hence only finitely many
coordinates occur. Fix their corresponding indices in a finite set
$F$. If $K$ has finitely many cycles, its degree is zero. Otherwise
the join of the $B_i$ for $i\in F$ suffices to decide every periodic
hit on the selected lengths. Indeed an accepting zero residue in the
tail guarantees a hit. For any other test with period $p$ and
threshold $h$, inspect just the rows $r<\max(3,h,p)$. Ignore
coordinates outside the finite table of $k_i$ for $i\in F$. For each
remaining pair ask the corresponding $B_i$ about $y$. On a positive
answer recover the unique possible length by simulation, check its
cycle for membership in $K$, and evaluate the test. The forest
part is decidable by Lemma~\ref{lem:forest}. Thus the c.e. degree
of satisfiability on $K$ belongs to $J$ by the two closure properties.
\end{proof}

The finite table in the upper reduction is allowed to depend on $K$.
In general the proof supplies no procedure to obtain it from a program
for $K$. The lack of uniformity in the lower reduction is equally
important. Uniformly enumerating a nonempty selection in every one
of infinitely many different columns would enumerate an infinite
subset of $I$.

\begin{corollary}\label{cor:nogreatest}
Some class of the form $\mathcal G(U)$ has a monadic spectrum with
no greatest degree, for both membership bounds.
\end{corollary}

\begin{proof}
We give the needed degree construction to avoid relying on any
density theorem. We use finite injury as in the method of
Friedberg~\cite{b-friedberg}. Construct uniformly c.e. sets $C_n$.
Write $D_{<n}$ for the set of pairs $\langle j,x\rangle$ with
$j<n$ and $x\in C_j$. For each $n,e$ require
\[
                     \Phi_e^{D_{<n}}\ne\chi_{C_n}.
\]
Order these requirements by their pair codes with smaller codes
having higher priority. At stage $s$ visit the first $s+1$ in that
order. Each requirement may own a witness, and after acting it may
impose a bound on the entries that lower priority requirements can
enumerate. A reset removes the bound, discards the witness and marks
the requirement as waiting. No discarded number is ever used again
as a witness.

Skip requirements that have acted since their last reset. For a
waiting requirement without a witness choose a number $x$ larger
than every previous witness and all current higher priority bounds.
Run the indicated computation on $x$ for $s$ steps with the current
finite columns. If it fails to halt, retain the witness. If it halts,
put $x$ in $C_n$ just when the result is zero. Set the bound to the
largest second coordinate queried in columns $j<n$, using zero if
none were queried. Mark the requirement as having acted and reset
all lower priority requirements visited so far, including at earlier
stages. This is a finite operation. Changes to $C_n$ do not affect
the computation that motivated them.

Inductively, each requirement is reset only finitely often, since
each of its finitely many predecessors acts at most once between
resets. After the last higher priority action its witness is private.
If it acts, all future lower priority enumerations respect its bound,
so the computation remains valid and disagrees with the final bit.
If it waits forever, convergence with the final oracle would be seen
at a sufficiently late stage, once all positive answers used had
appeared. Hence in this case the computation is partial. This proves
all requirements.

The degrees $\deg_T D_{<n}$ increase strictly, since the next join
computes $C_n$ and the preceding one does not. The union of their
lower cones within $\mathcal E$ is a degree ideal, since two elements
are bounded by a common term of the chain. Each member is strictly
below some later term, so there is no greatest member. Apply
Theorem~\ref{thm:ideals}.
\end{proof}

In this construction the ambient lengths cannot even be c.e. Their
projection onto the first coordinates would enumerate $I$, since
each $B_i$ is nonempty. In particular the absence of a greatest
degree here is consistent with the very small periodic quotient.
The quotient alone has lost the information about which finite
tests can be answered together by a single effective selection.

\section{Phase transitions for subgraphs and contiguous factors}\label{sec:phases}

Consider two ways of removing information from a discrete object. From a graph we may delete any vertices and edges. From a word we may delete a prefix and a suffix. In each case a class closed under the operation can admit infinitely many independent choices at its boundary. We study how those choices affect the degree of answering existential questions about the class. In particular, the input to a decision procedure is a query. The class over which we seek a witness stays fixed.

The two settings have different structural explanations for their boundaries. Long cycles and paths with branching at both ends control the graph case. A short repeated block with incompatible left and right extensions controls the word case. Both explanations supply an entire arithmetic progression of mutually incomparable objects on which queries act periodically. We give the structural arguments in detail, since the exact form of the incomparable objects will matter for the reductions.

\subsection{Subgraph classes}

All graphs here are finite, simple and undirected, and we include the empty graph. Membership is invariant under isomorphism. Write $G\leq H$ if there is an injective map from the vertices of $G$ to those of $H$ taking edges to edges. We may discard extra edges between retained vertices. Throughout this subsection a downset is a class closed under this relation. For $n\geq 3$ let $C_n$ be the cycle with $n$ edges. For $n\geq 1$ form the double-ended fork $F_n$ by adding two new leaves at each endpoint of a path of $n$ edges. This path is its spine. The graph $F_n$ has $n+5$ vertices.

We use $\mathrm{FO}$ for first-order logic with adjacency and equality. In $\mathrm{MSO}_1$ we may also quantify over sets of vertices. In $\mathrm{MSO}_2$ we have an edge sort, incidence, and quantification over edges and sets of edges as well. For a logic $L$ let $\mathrm{SAT}_L(K)$ be the set of its sentences having a model in $K$. When stating spectra we take $K$ to range over downsets of the ambient class with deterministic logarithmic-space membership on explicit inputs. We will also indicate which assertions require no resource bound.

\begin{theorem}\label{thm:graph}
For a subgraph-closed class $\mathcal C$ put
\[
 I_C=\{n\geq 3:C_n\in\mathcal C\},\qquad
 I_F=\{n\geq 1:F_n\in\mathcal C\}.
\]
The following assertions hold.
\begin{enumerate}
\item If both sets are finite, every downset $K\subseteq\mathcal C$ has decidable $\mathrm{MSO}_2$ satisfiability, without any presentation hypothesis on $K$ or $\mathcal C$.
\item If one set contains an infinite arithmetic progression, each c.e.\ degree is attained by both monadic satisfiability problems on the same logspace downset $K\subseteq\mathcal C$. We can require $\mathrm{FO}$ satisfiability on $K$ to be decidable and every member of $K$ to have maximum degree at most three and pathwidth at most two.
\item If $\mathcal C$ is defined by an $\mathrm{MSO}_2$ sentence, the two alternatives are exhaustive and effectively distinguishable given the sentence and the promise of subgraph closure. The first holds exactly when $\mathcal C$ is well-quasi-ordered.
\end{enumerate}
Consequently, in the definable case each monadic spectrum is either $\{\mathbf 0\}$ or the set of all c.e.\ degrees. The same spectra result if one allows polynomial-time or arbitrary computable membership.
\end{theorem}

\subsubsection{Bounding the part between branches}

We first prove the subgraph criterion of Ding~\cite{p-ding} in the form needed here. For an integer $b\geq 3$ let $\mathcal D_b$ consist of all graphs with neither $C_n$ nor $F_n$ as a subgraph for any $n>b$. The two bounds serve different purposes. Short cycles control the length of deviations along a path, while short forks keep its widely separated vertices from branching.

\begin{lemma}\label{lem:p-core}
In a graph in $\mathcal D_b$, a simple path between distinct vertices of degree at least three has at most $3b$ edges.
\end{lemma}

\begin{proof}
Suppose the path is $v_0,\ldots,v_m$ with $m>3b$. We construct the left end of a fork. If $v_0$ has two neighbors outside the path, use them as leaves at $v_0$. Otherwise it has a neighbor $v_i$ on the path with $i\geq 2$, since the graph is simple and $v_0$ has degree at least three. The edge to $v_i$ closes a cycle of length $i+1$, so $i\leq b-1$. Use $v_i$ as the new left end and $v_0,v_{i-1}$ as its leaves. The two leaves are distinct even for $i=2$. Discard any edge between them. The spine will continue from $v_i$ to the right.

Perform the reversed construction at $v_m$. The portions of the path used at the two ends are disjoint. An outside neighbor used at both ends would give a cycle of length $m+2$, which is impossible. The retained middle segment has length at least $m-2(b-1)>b$. Keeping just this segment and the four leaf edges produces a forbidden fork.
\end{proof}

\begin{lemma}[Subgraph criterion]\label{lem:p-ding}
A subgraph-closed class is well-quasi-ordered if and only if its two parameter sets $I_C,I_F$ are finite.
\end{lemma}

\begin{proof}
Distinct cycles are incomparable since a proper subgraph of a cycle is acyclic. In a copy of a fork inside a fork, both vertices of degree three must retain all their incident edges and the unique path between them. This forces the full graph. Either infinite parameter set therefore gives an antichain.

For the converse it suffices to prove that $\mathcal D_b$ is well-quasi-ordered. Start with a connected graph having at least one vertex of degree at least three, called a branch vertex. Delete the branch vertices temporarily. Each remaining component is a path, possibly a singleton. A cycle would already exhaust every degree on it and disconnect it from the branches. Each path has one or two incident edges to branches, since only its ends have unused degree, with two available incidences at a singleton.

A path with just one attachment forms a pendant arm together with its attaching edge. Record the length of the arm at the branch and remove its nonbranch vertices. Retain all branches, all edges between them, and all paths with two attachments together with their attaching edges. Call the resulting connected graph the core. A two-attachment path joining distinct branches, including the two attaching edges, has length bounded by $3b$ by Lemma~\ref{lem:p-core}. If the two attachments go to the same branch it forms a cycle of length at most $b$.

Every simple path in the core now has length at most $9b$. A path meeting no branch lies in a single retained piece. Otherwise the segment from its first to its last branch has length at most $3b$ by the lemma, or zero for a single branch. Each of the two remaining pieces has length at most $3b$. The number of branches and the number of arms at one branch may still be unbounded.

Root a depth-first search tree of the core at any vertex. Its height in edges is at most $9b$. Each edge of the core joins comparable vertices of this rooted tree. Indeed, if one endpoint is discovered first, the search from that endpoint cannot finish before its neighbor has been visited. At a vertex record the set of depths of its adjacent strict ancestors and the list of lengths of all its deleted arms, in any fixed order. Use the empty list where there are no arms. Compare the first labels by equality and the lists by subsequence embedding with each length allowed to increase. These labels form a wqo by Lemma~\ref{lem:higman}, since the depth sets have only finitely many possibilities.

Give the children of each vertex an arbitrary linear order. Rooted trees of bounded height with these labels are wqo under root-preserving embeddings that match children to a subsequence of children with recursively embedded subtrees. For height zero this is the label assertion. At the next height take a label and a finite list of trees of the preceding height, then use the product property and Lemma~\ref{lem:higman}. Here and below, the product property follows by successively taking infinite nondecreasing subsequences in the two coordinates. Such subsequences exist in any wqo by the infinite Ramsey theorem applied to whether earlier elements precede later ones in the order.

An embedding so obtained preserves depths and ancestry, hence every edge recorded by an ancestor label. Matched arms can be embedded as initial segments of distinct longer arms. Thus this comparison suffices for subgraph containment of the original connected graphs. Connected graphs without a branch are paths, ordered by size, or cycles of bounded length. These add a finite union of wqo classes. Finally list the components of each graph and apply Lemma~\ref{lem:higman} once more. Matching components separately gives a subgraph embedding, also for the empty list.
\end{proof}

\subsubsection{Deciding the bounded case}

A tree decomposition is a finite tree of vertex sets called bags. It covers all vertices, contains both ends of each edge together in some bag, and the bags containing any fixed vertex form a connected subtree. Its width is the maximum bag size minus one. Treewidth minimizes this width, and pathwidth requires the indexing tree to be a path. The empty graph admits a single empty bag.

If all cycles have length at most $b$, a depth-first search forest supplies a decomposition of width at most $b$. Take the bag at a vertex to contain it and its nearest $b$ ancestors, or all of them if fewer are available. A nontree edge joins an ancestor to a descendant and closes a cycle along their tree path. Hence its endpoints occur together in the descendant's bag. The bags containing a fixed vertex occupy the first $b$ levels below it together with its own node. Join the decomposition trees for different components by arbitrary tree edges.

We give the decision argument for bounded width explicitly. It is the finite-state approach to monadic definability and recognizability developed by Courcelle~\cite{p-courcelle}. We need an emptiness test for a class of models, so it is important to obtain all possible decompositions by a finite alphabet of operations.

\begin{lemma}\label{lem:p-width}
Given $b\geq 0$ and an $\mathrm{MSO}_2$ sentence, it is decidable whether the sentence has a finite simple model of treewidth at most $b$.
\end{lemma}

\begin{proof}
Use rooted ordered trees with zero, one or two children per node. A node carries a subset of the slots $\{1,\ldots,b+1\}$ and either no mark or a mark naming an unordered pair of distinct occupied slots. We use a mark to create an edge. View each occupied slot at a node as a vertex occurrence. Across a tree edge identify occurrences of the same slot if it is occupied at both ends. Thus for each slot its vertices correspond to connected components of its occupied nodes. Give each such vertex the unique representative at the highest node of its component. A mark joins the two vertices represented by its local slots. Require that no two marks join the same pair. The occupied slots give bags of a tree decomposition since every component is connected by construction.

Conversely, root any decomposition of width at most $b$ and assign slots from the root down. Retain the slot of each vertex shared with the parent and assign distinct remaining slots to the other vertices in the bag. When assigning new vertices, do not reuse a slot occupied by a different vertex at the parent across the same tree edge. This last condition can always be arranged by subdividing each tree edge with a bag equal to the intersection of the two bags. Across either resulting edge one bag contains the other. Connectivity ensures that all occurrences of one vertex agree. Replace a node of high arity by a binary tree of copies of its bag and use extra unary copies to give each assigned graph edge a separate mark. Every edge can be assigned to one bag containing its endpoints. These operations preserve the decomposition conditions. Thus the encodings cover precisely the required graphs.

We spell out why a sentence can be tested on the encoding. All slot predicates and marks are unary predicates on tree nodes. Connectivity of two nodes in the occupied part for a fixed slot is monadically definable. Require both to be occupied and require that every subset of occupied nodes containing the first and closed under occupied tree neighbors contains the second. Being a representative means being occupied with no occupied parent in that slot. An edge is a marked node, and its incidence with a representative is tested by slot membership in the mark and the connectivity formula. These formulas also express the condition excluding repeated edges.

Translate each vertex variable by a finite choice of slot and a node variable guarded by the representative predicate. A set of vertices uses one set of representatives for each slot. An edge variable uses a marked node and an edge set uses a set of marked nodes. Equality of vertex representatives requires both the same slot and the same node. These interpretations preserve the atomic predicates, and quantification ranges over exactly the intended elements and subsets, giving the translation by induction.

For completeness, the monadic formulas on these trees are effective finite-state tests. Encode a set variable by a bit at every node and an individual variable by a bit occurring exactly once, enforced by counting occurrences up to two. A bottom-up automaton checks membership, equality, node labels and the two child relations by remembering the bits at the root of each processed subtree and whether the desired event has occurred in it. Boolean operations use products and complementation relative to well-formed encodings. Existential quantification projects away the corresponding bits by guessing them. A nondeterministic automaton is determinized by computing the set of possible states from the sets at the children. This proves the assertion for every formula. To decide emptiness start from states possible at leaves and close under the finitely many transitions until no new state appears. Every state added is witnessed by a finite tree, and by induction on height every possible root state is added. An accepting state in this set is exactly the required witness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:graph}, part 1]
Choose $b\geq3$ bounding both parameter sets. By closure $\mathcal C\subseteq\mathcal D_b$. We may describe $\mathcal D_b$ by an $\mathrm{MSO}_2$ sentence. Quantify vertex and edge sets of a subgraph, requiring both endpoints of any chosen edge to be selected. Within it test for a connected $2$-regular graph of size greater than $b$, or a tree of size greater than $b+5$ with exactly two degree-three vertices, each adjacent to two leaves, and all remaining degrees one or two. The latter description forces a fork, since the unique path between the branch vertices uses the one remaining incidence at each. Forbid both witnesses. Connectivity uses cuts, and acyclicity says that every nonempty subset of the vertices induces a graph having a vertex of degree at most one. Indeed a cycle violates this test and a nonempty forest has an isolated vertex or a leaf.

By Lemma~\ref{lem:p-ding}, $\mathcal D_b$ is a wqo. The complement of $K$ within it is upward closed and has a finite basis. Each displayed finite obstruction can be tested by existentially naming distinct vertices and requiring its edges. Conjoin their exclusion, the sentence for $\mathcal D_b$, and the given query. Every model has treewidth at most $b$ by the search forest argument. Lemma~\ref{lem:p-width} decides existence. The finite basis is fixed for each $K$. The proof does not extract this basis from a membership algorithm.
\end{proof}

\subsubsection{Reading and selecting lengths}

We next need translations in both directions. To bound the degree from above we read a sentence on a sequence of graphs. To obtain the lower bound we use sentences selecting particular groups of lengths and rejecting the entire background.

\begin{lemma}\label{lem:p-traces}
On either sequence $C_n$ or $F_n$, each $\mathrm{MSO}_2$ sentence has an effectively ultimately periodic truth set in $n$. Each $\mathrm{FO}$ sentence has an effectively eventually constant truth value. Conversely, for either sequence and any effectively given ultimately periodic subset of its parameter range, one can construct an $\mathrm{MSO}_1$ sentence defining exactly the selected graphs up to isomorphism.
\end{lemma}

\begin{proof}
Represent $C_n$ on the $n$ positions of a finite linear order by using successive pairs and joining last to first. Name each edge by its tail in the cyclic orientation. For $F_n$ use $n+5$ positions, reserving the last four for leaves. Attach the first two reserved positions to the beginning of the spine and the other two to its end. The remaining $n+1$ positions in order give the spine. Orient all edges away from the first spine vertex and name each edge by its head. The edge names are then precisely the nonroot positions. First-order formulas in the order define all domains, adjacencies and incidence relations in these descriptions. In translating a set of edges use a set of positions restricted to edge names. The two sorts can use the same positions since each variable has a specified sort.

By Lemma~\ref{lem:words} the translated monadic sentence gives a finite automaton on unary words. Iterating its transition until the first repeated state yields a threshold and a period, with the fixed size shift subtracted for forks. This also computes the finite exceptional part.

For first-order formulas the translations remain first-order. Here is the finite-order argument for the stronger conclusion. With $r$ quantifiers still available, maintain an order-preserving correspondence of the selected positions in the two orders. Each gap between successive positions, including the two outside gaps, must have equal sizes on both sides or both sizes at least $2^r-1$. Equal gaps admit identical choices. For unequal large gaps and $r>0$, put $h=2^{r-1}-1$. If a new position leaves fewer than $h$ positions on one side of its gap, match that side exactly. The opposite side then has at least $h$ positions in both orders, since the initial lengths were at least $2h+1$. Otherwise leave at least $h$ on both sides in the second order. Previously selected positions are matched by their existing correspondents. This works from either order. Atomic comparisons agree, and these matching choices for each quantified variable prove by induction that formulas of rank at most $r$ agree under the invariant. Thus two orders of lengths at least $2^q-1$ agree on a translated sentence of rank $q$.

For the reverse translation, first enforce the exact cycle or fork shape using the degree and connectivity descriptions from part 1 applied to the whole graph. These use only vertex sets. On a fork remove the four leaves in the formula and choose one end of the spine as the initial vertex. On a cycle choose adjacent vertices $u,v$, start at $u$, and use adjacency with the pair $\{u,v\}$ suppressed. In either case the result is a path with a chosen initial vertex. Its order is definable. For distinct positions $x,y$, the position $x$ comes first if it is the initial vertex or if deleting $x$ disconnects $y$ from the initial vertex. Reachability after deletion is again tested by sets closed under the remaining adjacency.

The path contains $n$ positions for cycles and $n+1$ for forks. To test a residue modulo $p$, quantify $p$ vertex sets partitioning the path, put the initial vertex in color zero, and require each successor to advance the color by one modulo $p$. The last color determines the length modulo $p$. Adjust for the fixed shift as needed. Fixed sizes and lower bounds are first-order expressible by counting up to a fixed constant. Combine these tests for the exceptional lengths and the periodic tail. All choices of initial endpoint give the same length.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:graph}, parts 2 and 3]
Take $A_t=C_{a+dt}$ or $A_t=F_{a+dt}$ along a progression in the corresponding parameter set, where $d>0$ and $t\geq0$. We have already proved incomparability. For cycles take as background all linear forests, that is, disjoint unions of paths including isolated vertices. Every proper subgraph of a cycle has this form. Conversely, any linear forest embeds in a sufficiently long cycle by placing its path components in succession and deleting unwanted edges and vertices.

For forks take all disjoint unions of paths and at most two additional tree components. Each additional component must have a single vertex of degree three with at least two leaf neighbors, and all remaining degrees at most two. In any subgraph of a fork a surviving degree-three vertex keeps both original leaves. Two surviving branch vertices in the same component force the full fork. This proves that every proper subgraph is in the stated background. Conversely, each additional component consists of two leaves and a third arm at the branch, allowing the third arm also to have length one. Place the branches at different ends of a sufficiently long spine, extend their third arms inwards, and use spare spine vertices for all path components. Delete separating edges as needed. This realizes the graph as a proper subgraph, and works for all sufficiently large parameters on the progression. In both cases the background is consequently a downset inside $\mathcal C$ disjoint from the selected shapes.

The backgrounds have explicit monadic definitions. For the fork background require a forest of maximum degree three, at most two vertices of degree three, no two of them connected, and at least two leaf neighbors at each. For linear forests require a forest of maximum degree two. Both backgrounds have decidable monadic satisfiability by Lemma~\ref{lem:p-width}. In fact a path decomposition sweeps a path with bags of consecutive pairs, using singleton bags for isolated vertices. Insert a bag for each extra leaf together with its attachment while that attachment is present. Concatenate the decompositions for different components. The same sweep handles full forks. For cycles retain the first vertex throughout a path sweep so the closing edge is covered. The largest bag has at most three vertices.

Membership in either background, recognition of the two shapes and recovery of the progression index all use logarithmic space by Lemma~\ref{lem:walk}. One may first reject degrees above three and more than two vertices of degree three, using counters. Then determine components, tree conditions and the local degree tests. The size determines the parameter on the recognized shape, so checking the progression and computing $t$ need only arithmetic on integers of order at most the explicit graph size.

Substituting $a+dt$ into an ultimately periodic trace preserves effective periodicity. Conversely, a test on $t$ of period $p$ translates to a test on $n$ of period $dp$ after imposing the progression and adjusting the threshold and finite exceptions. Lemma~\ref{lem:p-traces} realizes the latter test in the smaller monadic logic with the shape guard that excludes the background. Theorem~\ref{thm:periodic} now gives a single logspace downset for each c.e.\ degree. The upper reduction uses the larger monadic logic and the lower reduction uses the smaller. The selected indices are unbounded in that construction, so first-order queries are decided by testing the background, the finite initial part, and the eventual constant from the lemma.

Finally, given an ambient monadic sentence, use Lemma~\ref{lem:p-traces} to compute both parameter sets. Each is finite or contains a computable infinite progression, according to whether the periodic tail is empty. Lemma~\ref{lem:p-ding} identifies the first case of the theorem. This procedure does not require checking closure. For any computable subclass the positive answers are c.e.\ by finite model enumeration, which proves the spectral bounds also under the relaxed membership requirements.
\end{proof}

\begin{example}
The class of forests contains every fork. Thus even with cycles excluded the two monadic logics attain all c.e.\ degrees on the same witnesses. In the other direction, take the class consisting of all linear forests and the individual cycles. For any computable downset the linear forest part has decidable monadic satisfiability by part 1. Its cycle part is either finite, in which case its members can be built into an algorithm, or unbounded, in which case the first-order tail test applies. Thus every such downset has decidable first-order satisfiability although the two monadic spectra are full.
\end{example}

\subsection{Words under contiguous factors}

Fix a finite alphabet $\Sigma$. A factor of a word $w$ is a word $v$ with $w=uvz$ for some $u,z\in\Sigma^*$. The empty word is a factor of every word. A language closed under taking factors is called factorial. The order here is stricter than scattered subword containment, so Higman's lemma does not decide the issue directly.

Atminas, Lozin and Moshkov~\cite{p-factorial} give a decision procedure for factorial languages specified by finitely many forbidden factors. Lhote, Lopez and Sch\"utze~\cite{p-words} study well-quasi-ordering under several word orders and obtain decision procedures including the regular case. We give a direct run argument to produce an antichain with an explicit length parameter whenever well-quasi-ordering fails. This is the extra information used in the degree calculation.

\begin{theorem}\label{thm:word}
Let $L\subseteq\Sigma^*$ be regular and factorial. For a factorial $K\subseteq L$, consider the problem, given a finite automaton, of deciding whether it accepts any member of $K$. As $K$ ranges over logspace languages the spectrum is $\{\mathbf 0\}$ if $L$ is wqo under factors and all c.e.\ degrees otherwise. One can decide the case from an automaton for $L$. In the first case every factorial subclass is regular. In the second case the witnesses can also be chosen to have decidable first-order satisfiability on ordered words with letter predicates.
\end{theorem}

\begin{proof}
For a wqo language $L$ the complement of $K$ in $L$ has a finite basis $E$. Thus
\[
 K=L\setminus \bigcup_{e\in E}\Sigma^*e\Sigma^*.
\]
This is regular and intersection emptiness is decidable.

To determine the case, fix a deterministic automaton for $L$ with $N\geq1$ states. Consider factorizations $xyz$ of accepted words where $1\leq |y|\leq N$ and the run returns after $y$ to the state reached after $x$. Test whether at least one of the following conditions holds:
\[
 x\text{ is a suffix of some }y^k,\qquad
 z\text{ is a prefix of some }y^\ell
 \quad(k,\ell\geq0).
\]
The existence of a factorization failing both conditions is decidable. Enumerate the finitely many loop labels and base states. For each, the incoming words from the initial state and outgoing words to accepting states are regular languages. The suffixes and prefixes of $y^*$ are regular as well, by allowing any reachable initial state or any coaccessible final state in an automaton for $y^*$. Check whether each of the two respective differences is nonempty. The choices of incoming and outgoing words are independent once the loop and state are fixed.

Suppose first that every such occurrence passes at least one test. Divide an accepted word into successive blocks of $N$ letters and a final remainder of length less than $N$. In each complete block select a nonempty loop using a repeated state among the $N+1$ state visits. Consider the first selected loop failing the suffix test on its left. The word from the start of that loop to the end is a prefix of a power of its label, by the right test. If there is a preceding loop, the word through the end of that preceding loop is a suffix of a power of its label. When there is no preceding loop use the empty left word. The intervening gap has length at most $2N$. If there is no failure, take the prefix through the last selected loop as the left word and the empty word as the right word. The remaining gap again has length at most $2N$. A word shorter than $N$ can be taken entirely as the gap.

There are only finitely many choices of loop labels, empty-side flags and gap word. With these fixed, the possible left parts form a suffix chain, and the possible right parts form a prefix chain. Indeed two suffixes of powers of a fixed word are suffixes of a common power, and the prefix argument is identical. In any infinite sequence choose infinitely many words with the same data and then an increasing pair of their two lengths in the componentwise order. The shorter left part ends at the gap and the shorter right part starts there, so the whole earlier word is a factor of the later one. This proves the wqo assertion in this case.

Now take a loop occurrence failing both tests. All words $w_n=xy^n z$ with $n\geq1$ belong to $L$. Suppose $w_n$ occurs as a factor of $w_m$ with $m>n$. Write $l,r$ for the numbers of unused letters on the left and right. The inner $y^n$ lies entirely in the outer $y^m$, since the lengths of the fixed ends are identical. The two doubly infinite periodic continuations agree on a full period and hence everywhere. If $l\geq|x|$, the inner $x$ lies wholly in the outer periodic block and ends at a boundary of the inner periods. It must be a suffix of a power of $y$. Likewise $r\geq|z|$ would force $z$ to be a prefix of a power of $y$. We have proved
\[
 (m-n)|y|=l+r<|x|+|z|.
\]
Put $d=1+|x|+|z|$. The language $A=\{xy^{1+dt}z:t\geq0\}$ is therefore a regular antichain.

Take the background to be all proper factors of members of $A$. It is factorial, contained in $L$, and disjoint from $A$. It is regular by the same quotient construction used for suffixes and prefixes, requiring at least one letter removed on at least one side. Thus regular hits on the background are decidable. Recognition uses finite automata, and the length recovers $t$ by subtracting the constant part and dividing by $d|y|$. For any regular query the transformation induced by $y^d$ iterates on a finite set of states, giving an effective periodic trace. Every ultimately periodic choice of $t$ conversely defines a regular subset of $A$ by finite union and repetition. Apply Theorem~\ref{thm:periodic}. The upper bound for the spectrum follows from enumeration as before.

For the first-order claim, a word $xy^{1+dt}z$ consists of fixed ends and $t$ copies of a fixed nonempty block $y^d$. A position is specified either by one of finitely many end positions or by a block index and an offset within the block. Translate a quantified position by a finite disjunction over these choices, quantifying an order variable for the index in the block case. Letter predicates are determined by the choice and comparisons use block order and then offsets. This translates first-order queries to first-order sentences on an order of size $t$. The gap argument of Lemma~\ref{lem:p-traces} gives effective eventual constancy, and background hits are decidable by Lemma~\ref{lem:words}. Unboundedness of the selected indices finishes the proof.
\end{proof}

The hard instances in both proofs use only one varying integer. In the graph case we can read its residue by traversing a definable path. In the word case the repeated block itself is visible to finite automata. First-order queries in either setting eventually lose the ability to distinguish those residues, which explains how the same fixed downset can support different satisfiability degrees for the two kinds of query.

\subsection{A sharp first-order change at two cycles}\label{sec:two}

In the two preceding constructions the first-order problem stayed
decidable for the particular selections used in the lower bounds.
For graphs of maximum degree two one can say precisely how many
cycle components are needed to overcome this limitation. For an
integer $b\geq0$ let $X^{(b)}$ consist of the graphs of maximum
degree at most two with at most $b$ cycle components. Each is a
subgraph ideal. There is no restriction on the number of path
components. Write $\sqcup$ for disjoint union.

\begin{theorem}\label{thm:two}
Every computable subgraph ideal in $X^{(1)}$ has decidable first-order
satisfiability.
For $b\geq2$, each c.e. degree occurs on a logspace subgraph ideal
in $X^{(b)}$ simultaneously for first-order logic and both monadic
logics. Thus for either membership bound,
\[
 \operatorname{Spec}_{\mathrm{FO},\mathcal R}(X^{(b)})=
 \begin{cases}
 \{\mathbf 0\} & b\leq1,\\
 \mathcal E & b\geq2 .
 \end{cases}
\]
\end{theorem}

\begin{proof}
We first record how to treat a varying forest as an extra parameter.
Fix a computable ideal $K$ in $X^{(1)}$. For a linear forest $F$ put
\[
                 N_F=\{n\geq3:C_n\sqcup F\in K\}.
\]
If $F$ is a subgraph of $F'$, then $N_{F'}\subseteq N_F$. In
particular the forests with infinite $N_F$ form a downset $Y$.
By the wqo of linear forests its complement is generated by finitely
many forests $F_1,\ldots,F_k$. For $F$ outside $Y$ we therefore have
\[
                      N_F\subseteq\bigcup_{i=1}^k N_{F_i}.
\]
The right hand side is finite. Fix a bound $M\geq3$ strictly
exceeding every number in this union. Thus whenever a length at
least $M$ works for $F$, arbitrarily large lengths work for $F$.
No effective access to the basis or to $M$ is needed to prove the
existence of a decision procedure for this fixed $K$.

For a first-order sentence $\varphi$ of quantifier rank $q$, the
truth of $\varphi$ on $C_n\sqcup F$ is constant for all sufficiently
large $n$, with a threshold computable from the sentence independently of $F$. Indeed
use the linear order on the cycle positions, with adjacency defined
by consecutive positions and the pair of endpoints. One can expand
each vertex quantifier into the two possible components of the
description, the order and the forest. Cross equalities and cross
edges are false. The resulting expression uses disjoint sorts and
has computably bounded rank $q'$ after expanding the adjacency
formula. Match every forest choice by the identical vertex and
every order choice by the gap argument of Lemma~\ref{lem:p-traces}.
The invariant is preserved if a quantifier is spent in the forest,
since this only lowers the required gap size. Thus we may take
$h=\max(3,2^{q'}-1)$.

Test first the forest-only part of $K$ by Lemma~\ref{lem:forest}.
For each $3\leq n<M$ the forests with $n\in N_F$ constitute a fixed
downset. On this downset ask for $\varphi$ after adjoining the fixed
cycle $C_n$. This is a forest sentence, since a quantifier can be
expanded into one forest quantifier and a disjunction over the
finitely many named vertices of the cycle. For the remaining large
lengths use the following two tests.
\begin{enumerate}
\item Ask on $Y$ for $\varphi$ after adjoining $C_{\max(h,M)}$.
A positive answer works because that forest admits unboundedly
many lengths and the truth has stabilized.
\item For $M\leq n<h$ one still has to know if exactly $n$ is
available. We explain below why these questions can be answered.
\end{enumerate}

The difficulty is that $h$ varies with the input. We cannot store
a separate finite basis for each of the infinitely many possible
fibers. Instead, for a specified $n$, form the forest sentence
$\psi(F)=\varphi(C_n\sqcup F)$ by the expansion just described.
Compute a finite list of forests satisfying $\psi$ such that every
forest satisfying $\psi$ contains a member of the list. Start with
the empty list. Ask whether there is a forest satisfying $\psi$
and avoiding every listed subgraph. This is decidable on all forests
by Lemma~\ref{lem:forest}, since the forbidden occurrences are
first-order expressible. If so, find one by enumeration and append
it. An infinite run would produce a bad sequence of linear forests,
so eventually the answer is negative. Check $C_n\sqcup F\in K$ for
the listed forests $F$ by the assumed algorithm. A positive answer
is sufficient, and if there is any witness then some listed forest
passes this check by downward closure. This completes the second
step. Conversely, any witness with $n\geq\max(h,M)$ has its forest
in $Y$ and is covered by the first step. The decision procedure is
complete.

The membership condition cannot be dropped. For an arbitrary set
$U$ of lengths, a first-order sentence specifying the entire finite
adjacency table of $C_n$ and requiring exactly $n$ vertices tests
$n\in U$ on $\mathcal G(U)\subset X^{(1)}$.

For the lower bound with two cycles fix a c.e. set $W$ and an
enumerator. Let $a_n=(n+3)!$ for $n\geq0$. Take all of $X^{(1)}$
and add exactly the graphs
\[
 C_{a_n}\sqcup C_{a_s},\quad n<s,\qquad
 \begin{cases}
 \text{always} & n\text{ even},\\
 \text{if }x\text{ has appeared by step }s & n=2x+1 .
 \end{cases}
\]
Call the result $K_W$. Every proper subgraph of an added graph has
at most one cycle, so this is an ideal in $X^{(2)}$. Degree checks
and component counts use Lemma~\ref{lem:walk}. When there are two
cycles require that there be no other component and check their
sizes in increasing order against the factorials. If the number of
vertices is $v$, then $s=O(\log(v+2))$. As before, bounded
simulation and capped arithmetic suffice in logarithmic space.

Given $x$, set $a=a_{2x+1}$. Ask in first-order logic that every
vertex have degree two, that there be a component which is a cycle
of size $a$, and that there be more than $a$ vertices outside that
component. The named cycle is specified by $a$ distinct variables
and its edges, since degree two precludes further incident edges.
The outside condition uses $a+1$ further distinct variables. No
graph in $X^{(1)}$ qualifies. Among the added graphs, it is exactly
the smaller cycle that must have length $a$. Thus a positive answer
is equivalent to $x\in W$. Requiring only a cycle of that length
would let the larger cycle supply a false positive.

For the upper bound first decide the $\mathrm{MSO}_2$ query on
$X^{(1)}$. Use the regular forest code of Lemma~\ref{lem:forest}
with an optional initial block of at least three letters of a new
kind. Within this block join successive vertices and wrap the last
to the first. The block is disjoint from the forest and its positions
also name its outgoing edges in cyclic order. This gives the same
effective interpretation and emptiness algorithm as for a forest.
On the pairs of cycles interpret the graph on a word $0^a1^b$,
$a,b\geq3$, with both blocks wrapped separately. Obtain a deterministic
automaton with $m$ states by Lemma~\ref{lem:words}.

For each letter the transition is a function on the state set. From
each starting state iteration enters a cycle after at most $m$
steps and the cycle length is between $1$ and $m$. Hence for $j\geq m$
the transition induced by $a_j$ repetitions is independent of $j$,
since all the cycle lengths divide $(j+3)!$. For $n<s<m$ check the
pairs directly. For each $n<m$ and $s\geq m$ the automaton gives
a single answer independent of $s$. If it accepts, an even $n$
suffices and an odd $n$ requires one question to $W$. An eventual
entry is enough because $s$ can be arbitrarily large. For $m\leq n<s$
there is again only one automaton answer and a permitted pair with
even $n$ always exists. This proves the upper reduction for the
larger logic, and the first-order lower reduction then gives the
same degree for all three logics. For $b>2$ the same ideal lies in
$X^{(b)}$.
\end{proof}

The second cycle changes what an exact finite test can accomplish.
The first cycle can name a question, while a larger component can
record an arbitrarily late positive answer. If that component is
instead a forest, the finite list computed from the sentence always
suffices at each fixed first length. In particular the number of
path components cannot play the same role as an additional cycle.

\subsection{Classifying first-order spectra in maximum degree two}
\label{sec:twofull}

For a graph $G$ of maximum degree two, let $\lambda_2(G)$ denote the
second largest length of a cycle component, counted with multiplicity.
Set $\lambda_2(G)=0$ if there are fewer than two such components.
A bound on $\lambda_2$ permits arbitrarily many short cycles.

\begin{theorem}\label{thm:second}
Let $X$ be an $\mathrm{MSO}_2$-definable subgraph ideal of maximum
degree at most two. For either membership bound,
\[
 \operatorname{Spec}_{\mathrm{FO},\mathcal R}(X)=
 \begin{cases}
 \{\mathbf 0\}&\text{if }\lambda_2\text{ is bounded on }X,\\
 \mathcal E&\text{otherwise}.
 \end{cases}
\]
The alternative is decidable from a defining sentence under these
promises. The first assertion requires no definability hypothesis.
In the second case a single logspace subideal for each degree
realizes it simultaneously for all three graph logics.
\end{theorem}

\begin{proof}
Suppose first that $\lambda_2\leq b$, with $b\geq3$. Let $Z_b$ consist
of all graphs of maximum degree at most two having only cycles of
length at most $b$. Every graph under consideration lies in $Z_b$
or has the form $C_n\sqcup F$ with $n>b$ and $F\in Z_b$.

We verify the three properties needed to substitute $Z_b$ for
linear forests in Theorem~\ref{thm:two}.
\begin{enumerate}
\item The class $Z_b$ is a downset and is wqo. The component alphabet
is the chain of paths together with the finitely many cycle types
$C_3,\ldots,C_b$ ordered by equality, with no comparisons needed
between types and paths. This alphabet is wqo by passage to one of
finitely many parts. Higman's lemma on component lists gives the claim.
\item Satisfiability on $Z_b$ is decidable by the word coding for
forests with extra blocks for cycles. Use a distinct letter for
cycle vertices, permit blocks of that letter of lengths three
through $b$, and include the separator after every block. Within
each cycle block wrap the last vertex to the first. Belonging to
the same block means that no separator lies between the positions,
so this gives a word interpretation including the edge names.
The set of valid codes is regular. Finitely many forbidden subgraphs
can be conjoined to the query, proving decidability on every fixed
downset of $Z_b$ by the finite basis argument.
\item Given a sentence on $Z_b$, one can compute a finite list
of models covering all its models from below. Repeatedly test for
a model avoiding the list, adding a witness by enumeration when the
test succeeds. The two properties just proved give termination and
correctness exactly as for forests.
\end{enumerate}
For a computable subideal use $N_F$ with $n>b$ and $F\in Z_b$.
The first property bounds the finite fibers uniformly by a constant
$M>b$ using the basis of the complement of $Y$. The second decides
the part in $Z_b$, the finitely many fixed small fibers, and the
query on $Y$ with one large cycle adjoined. The third decides the
variable finite range $M\leq n<h$ using membership in the subideal.
The order comparison on the long cycle still works with an arbitrary
identical graph in the other sort. This proves the bounded assertion.

For the converse consider the language
\[
           \{0^u1^v:u,v\geq3,\ C_u\sqcup C_v\in X\}.
\]
Construct a deterministic automaton for it using the wrapped blocks
of Theorem~\ref{thm:two}. By downward closure the function
$\lambda_2$ is unbounded exactly when this language has words with
both block lengths arbitrarily large. If the automaton has $m$ states,
put $h=\max(3,m)$ and $d=m!$. Beyond $h$ the action of each letter
power depends only on its exponent modulo $d$, by the iteration
argument for functions on $m$ states. Hence the unbounded case
occurs exactly when a pair of accepted lengths $c,c'$ exists in
$[h,h+d-1]$ in each coordinate. This is a finite decision test.
In that case we have the entire rectangle
\[
                  C_{c+di}\sqcup C_{c'+dj}\in X
                      \qquad(i,j\geq0).
\]

Use as background all linear forests and all graphs with one cycle
of length in either progression and an arbitrary linear forest.
This background is contained in $X$. To see this, keep the desired
cycle of a pair and take the other long enough to contain the
required forest. A cycle of sufficiently large length contains
any prescribed linear forest by cutting it into paths and deleting
surplus vertices. The background is downward closed, has logspace
membership by component counting, and admits the regular code used
for $X^{(1)}$ with the possible cycle block restricted by a regular
length test.

With $a_n=(n+3)!$ use the same activation rule as in
Theorem~\ref{thm:two}, now admitting the graphs
\[
                   C_{c+d a_n}\sqcup C_{c'+d a_s},\qquad n<s.
\]
Every proper subgraph belongs to the background. Since $|c-c'|<d$,
the first displayed length is strictly smaller. Decode in increasing
order, subtract the offsets and divide by $d$ before the factorial
test. All constants are fixed, so the space bound is unchanged.
Asking for a component of size $c+d a_{2x+1}$ with more than that
many outside vertices in a two-regular graph again tests $x\in W$.
For any new monadic query let its two-block automaton have $m'$
states. For $j\geq m'$ both exponents $c+d a_j$ and $c'+d a_j$
are beyond the transient bound and take fixed residues modulo $m'!$,
separately for each block. Thus the finite pairs, the finitely many
small first indices with unbounded second index, and the large pairs
are decided exactly as in Theorem~\ref{thm:two}. This proves the
matching upper bound.
\end{proof}

For these ambient classes the two logical thresholds can now be read
together. Forks are excluded by the degree bound. Theorem~\ref{thm:graph}
therefore tests unboundedness of the \emph{largest} cycle length for
monadic logic. First-order logic tests unboundedness of the
\emph{second largest}. The distinction remains even if the first
threshold has already been crossed by a class as simple as all single
cycles together with all linear forests.

\section{Consequences and open questions}\label{sec:questions}

\subsection{Recovering finite tests from ambient satisfiability}

On a class $\mathcal G(U)$ we can read the size of the quotient
directly from a sequence of integers. Put
\[
 b_U(p)=\bigl|\{a:0\leq a<p,\ 
            |\{t\in U:t\equiv a\bmod p\}|=\infty\}\bigr|.
\]
For $p\mid q$ the partition for $q$ refines that for $p$, and
each infinite part for $p$ contains at least one infinite part for
$q$. Thus $b_U(p)\leq b_U(q)$. It suffices to consider the sequence
$b_U(n!)$, since every period divides some factorial.

\begin{proposition}\label{prop:residues}
For any $U$ the quotient $\mathcal T(U)/\mathrm{Fin}$ is finite
if and only if $b_U(n!)$ is bounded. If bounded with maximum $b$,
the quotient has exactly $2^b$ elements.
\end{proposition}
\begin{proof}
For a fixed $p$ the unions of residue classes give a subalgebra of
the quotient with exactly $2^{b_U(p)}$ elements. Finite residue
classes vanish and the remaining classes are disjoint and nonzero.
The subalgebras for $n!$ form an increasing chain. Their union is
the whole quotient, because changing an initial segment has no
effect there. An increasing chain with bounded finite cardinalities
eventually stops changing. If $U$ is finite this includes the
one-element quotient with $b=0$.
\end{proof}

The numbers $b_U(p)$ involve infinitude tests. Even when we have a
decision procedure for nonemptiness, a direct search for more and
more elements need never certify infinitude. There is a way around
this difficulty if the abstract quotient is finite.

\begin{proposition}\label{prop:finiteambient}
Suppose tests on a computable domain have the first two properties
of Definition~\ref{def:b-tests}, with a decision procedure for
nonemptiness in place of the third. If the quotient by finite sets
is finite, then finiteness is decidable and finite extraction is
possible.
\end{proposition}
\begin{proof}
On a finite domain use the fixed list of elements, so assume the
domain is infinite. Select representatives $B_1,\ldots,B_b$ for
the atoms of the quotient. In a finite Boolean algebra each
nonzero element lies above a minimal nonzero element by finite
descent. Distinct such atoms are disjoint and their join is the
unit, since otherwise the complement of the join would contain
another atom. Subtract earlier representatives from later ones
and add the uncovered finite remainder to the first. This gives
an actual partition by infinite tests, still denoted by $B_i$.
The choice of its finitely many codes is nonuniform.

For any test $Q$, exactly one of
\[
                     B_i\cap Q,\qquad B_i\setminus Q
\]
is finite, by atomicity and infinitude of $B_i$. For each of the
two pieces try cutoffs $m=0,1,\ldots$, asking whether removing the
domain elements below $m$ leaves the empty set. These are available
questions by singleton codes, Boolean operations and decidable
nonemptiness. Alternating the two searches identifies the finite
piece and lists its members by direct inspection below the successful
cutoff. If any $B_i\setminus Q$ is finite, the test $Q$ is infinite.
Otherwise concatenate the finite intersection lists. This decides
the required alternative and performs extraction.
\end{proof}

\begin{corollary}
If monadic satisfiability on $\mathcal G(U)$ is decidable and
$b_U(n!)$ is bounded, every computable subideal has decidable
monadic satisfiability, for either monadic logic.
\end{corollary}
\begin{proof}
Exact cycle sentences decide membership in $U$, and the reverse
translation of Lemma~\ref{lem:cyctrace} decides nonemptiness of
each periodic test on $U$ by an ambient query. The two propositions
and Corollary~\ref{cor:b-full} give the trivial hit spectrum.
Apply \eqref{eq:cycledegree}.
\end{proof}

For example, one may restrict the cycles to an arbitrary infinite
computable subset of the factorials. Every period then has exactly
one infinite residue. A query accepting residue zero in its tail
has a witness, and otherwise it suffices to check the finitely many
factorials with indices below the maximum of the threshold, period
and three. This verifies the ambient hypothesis directly. In
Theorem~\ref{thm:splits} the same residue counts hold, but there
need be no computable bound on the length contributed by a small
row if it contributes at all.

\subsection{What a comparison between presentations must preserve}

A translation of all sentence codes is more than one needs to
compare spectra. For example, let $A$ and $B$ be quotients for
two families admitting finite extraction. Suppose there is a
computable map on quotient names taking every nonzero element to a
nonzero element and every pair of disjoint nonzero elements to a
disjoint pair. Even independence of the output name from the choice
of input representative is unnecessary here.

\begin{proposition}\label{prop:compare}
Under these hypotheses the computable hit spectrum for the first
family is contained in that for the second. If there are such maps
in both directions, the spectra agree. The same statements hold
for the unary logspace spectra under the hypotheses of
Theorem~\ref{thm:clock}.
\end{proposition}
\begin{proof}
Apply the map term by term to a disjoint sequence of names computed
by a degree $\mathbf d$. Its image witnesses the corresponding
property of $\mathbf d$ for the second algebra. The degree zero is
available independently by the empty selection. The assertions
follow from Theorems~\ref{thm:criterion} and~\ref{thm:clock}.
\end{proof}

A computable quotient isomorphism is a special case. The maps in the
proposition need not lift to isomorphisms of the full test fields.
For instance one can send the finite--cofinite algebra with its
usual codes into the algebra of clopen subsets of binary sequence
space. Here a basic cylinder consists of the infinite binary
sequences extending a fixed finite word, and we take finite unions
of cylinders as the codes. Send singleton $n$ to the cylinder for
$1^n0$, extend by finite unions and take complements for cofinite
sets. The cylinders are pairwise disjoint and nonempty, so the
required properties follow. For the reverse comparison take a
nonempty finite union, choose the first listed cylinder and return
the singleton whose index codes that cylinder's word injectively.
For the empty list return the empty set. Disjoint nonempty unions
cannot choose the same cylinder. Yet the algebras are not isomorphic,
since every nonempty union contains the two disjoint nonempty
children of one of its cylinders, while the finite--cofinite algebra
has atoms. Both presentations occur as quotients by
Theorem~\ref{main:cycles}. Thus even mutual translations of this
weak kind can identify spectra across different isomorphism types.

\subsection{Questions left by the classification}

Three questions concern different data in the proofs.

\paragraph{The finite part.}
For the class in Theorem~\ref{thm:splits}, when is the spectrum of
splits unchanged by the unary logspace requirement? A fixed
enumeration of $D$ fixes the size of the input on which a split
must be recognized. The proof for computable membership waits for
the split to announce a side. That wait is unbounded even after
the original enumeration has announced the element. The issue is
whether a different split of the same degree can always be used.

\paragraph{The quotient.}
Which upward closed families of nonzero c.e. degrees occur as the
nonzero part of the spectrum of a computable presentation of the
finite--cofinite algebra with effective finite extraction on the
underlying tests? Theorem~\ref{main:graph} permits the omission of
an entire prescribed low cone. Its construction uses the chosen
oracle in building the presentation. It does not produce a single
presentation omitting the nonzero degrees of every low oracle.

\paragraph{The logic.}
Does a decidable first-order spectral dichotomy persist on
$\mathrm{MSO}_2$-definable subgraph ideals of maximum degree three?
Theorem~\ref{thm:second} uses the fact that deleting one long cycle
leaves a wqo class when the second cycle length is bounded. Already
in degree three, long double-ended forks form an antichain in
forests. Any extension must therefore treat connected shapes as well
as the number of independent components.

\phantomsection
\end{document}